\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,microtype,needspace,etoolbox}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\hypersetup{pdftitle={Sharp stability for affine quermassintegrals of Borel sets and the affine BV inequality},pdfauthor={Zirun Nie},pdflang={en}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\pretocmd{\section}{\Needspace{8\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{5\baselineskip}}{}{}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\newcommand{\eps}{\varepsilon}
\newcommand{\sph}{\mathbb S}
\newcommand{\ind}{\mathbf 1}
\newcommand{\HH}{\mathcal H}
\newcommand{\Q}{\mathcal Q}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\divs}{div}
\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries
Sharp stability for affine quermassintegrals of\\
Borel sets and the affine BV inequality\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 1.0, 31 December 2026
\end{center}

\noindent\textbf{Abstract.}
We answer Abas's question on Petty's projection inequality for Borel sets and prove Nguyen's conjecture on the affine Sobolev inequality for functions of bounded variation. In both problems the optimal stability exponent is $1/2$.
For every projection dimension $1\le k<n$, the deficit in the affine quermassintegral inequality controls the squared relative volume distance to an ellipsoid of equal volume. The result holds even when only fibers of positive measure count towards the projection.
We identify the optimal small-deficit constants by variational formulas on the sphere. For projection power means of order $s>-n$ the optimal global and small-deficit constants for distance to a ball both diverge like $(s+n)^{-1/2}$. We compute the local coefficient and express the global one by an entropy quotient over ellipsoids. The global coefficient is strictly larger in every odd dimension and, for lines and hyperplanes, in every dimension above two.
The main step is a second variation bound for sets with no boundary regularity. Projective transformations preserving the ball control a radial moment. Comparing a single projection with a succession of small rotations then shows that the rescaled boundary approaches a graph. This gives the same leading constants for Borel sets as for smooth strictly convex bodies.

\section{Affine projection and Sobolev deficits}

For $1\le k<n$, let $G(n,k)$ carry its invariant probability measure $dH$, and let $P_H$ be orthogonal projection onto $H$. Write $\kappa_j$ for the volume of the Euclidean unit ball in dimension $j$, and $B$ for the unit ball in $\R^n$. Fix a Borel set $E\subset\R^n$ with $0<|E|<\infty$. Put $V(E)=|E|/\kappa_n$ and
\[
 g_{E,H}(y)=\int_{H^\perp}\ind_E(y+z)\,dz,\qquad
 S_H(E)=\{y\in H:g_{E,H}(y)>0\}.
\]
We use the normalized projection volumes
\[
 m_E(H)=\frac{|S_H(E)|}{\kappa_k},\qquad
 \widetilde m_E(H)=\frac{|P_HE|}{\kappa_k}.
\]
An isolated $k$-disk added to the ball can increase $\widetilde m_E$ on an open set of directions without changing $m_E$.
With $\infty^{-n}=0$, define
\begin{equation}\label{def:D}
 D_k(E)=1-V(E)^k\int m_E^{-n}\,dH,\qquad
 \widetilde D_k(E)=1-V(E)^k\int\widetilde m_E^{-n}\,dH .
\end{equation}
Thus $\widetilde D_k=1-(V^{k/n}/\mathcal A_k)^n$ for the normalization $\mathcal A_k=(\int\widetilde m_E^{-n})^{-1/n}$ of the affine quermassintegral.
We write
\[
 \alpha(E)=\inf_{\substack{Q\ \mathrm{ellipsoid}\\ |Q|=|E|}}\frac{|E\triangle Q|}{|E|}.
\]

Lutwak's affine isoperimetric inequalities for convex bodies were proved in full by Milman and Yehudayoff \cite{MY}. Gardner \cite[Problem~9.4]{Gardner} asked for the extension to compact sets.
Milman and Yehudayoff treated lines, Abas \cite[Theorem~6]{Abas} proved the hyperplane inequality for Borel sets, and Zhao \cite[Theorem~1]{Zhao} proved the remaining inequalities, including the positive-fiber versions.
We use these sharp inequalities and their equality cases as inputs. In particular,
\begin{equation}\label{known}
 0\le D_k(E)\le\widetilde D_k(E),\qquad
 D_k(E)=0\quad\Longleftrightarrow\quad E\text{ agrees a.e. with an ellipsoid}.
\end{equation}

For $k=n-1$, Abas \cite[p.~27, Open questions]{Abas} asks for the optimal rate of control of $\alpha(E)$ by the deficit in his inequality~(5), which is $\widetilde D_{n-1}$ at $V=1$.
Lin and Wu \cite[Theorem~1.1]{LW} obtained the square-root rate for convex bodies. Their analysis uses the Lipschitz radial graph available near a convex extremizer. We allow arbitrary disconnected sets, including unbounded sets of finite volume.

\begin{theorem}\label{thm:affine}
For every $1\le k<n$ there is a finite $C_{n,k}$ such that
\[
 \alpha(E)\le C_{n,k}\sqrt{D_k(E)}\le C_{n,k}\sqrt{\widetilde D_k(E)}.
\]
The exponent is optimal even on smooth strictly convex bodies.
In fact, put $X_E=V(E)^k m_E^{-n}$. There is an ellipsoid $Q$ of volume $|E|$ such that
\begin{equation}\label{joint}
 \frac{|E\triangle Q|}{|E|}+
 \|\sqrt{X_E}-\sqrt{X_Q}\|_{L^2(G(n,k))}\le C_{n,k}\sqrt{D_k(E)} .
\end{equation}
The same estimate holds for ordinary projections with tildes throughout.
\end{theorem}

Our second result concerns the affine Sobolev inequality of Zhang \cite{Zhang} and Wang \cite{Wang}. Set $q=n/(n-1)$. We use Nguyen's convention that $BV(\R^n)$ consists of real $f\in L^q(\R^n)$ whose distributional gradient is a finite vector-valued Radon measure. Write $|D_u f|(\R^n)$ for the total variation of the derivative in direction $u$. All spherical measures $d\sigma$ are probabilities. For $f\ne0$ the affine energy and deficit are
\[
 \mathcal E_1(f)=n\kappa_n
 \left(\int_{\sph^{n-1}}
  \left(\frac{|D_u f|(\R^n)}{2\kappa_{n-1}}\right)^{-n}d\sigma(u)\right)^{-1/n},
 \qquad
 \delta_a(f)=\frac{\mathcal E_1(f)}{n\kappa_n^{1/n}\|f\|_q}-1 .
\]
Following Nguyen \cite[Theorem~1.2 and pp.~5--6 of the preprint]{Ngu}, put
\[
 d_a(f)=\inf_{\substack{w=c\ind_Q,\ Q\ \mathrm{ellipsoid}\\ \|w\|_q=\|f\|_q}}
 \frac{\|f-w\|_q^q}{\|f\|_q^q}.
\]
Nguyen proved $d_a(f)\le C_n\delta_a(f)^{1/(1680n)}$ and proposed $1/2$ as the sharp power. The result of Lin and Wu gives this exponent on indicators of convex bodies.

\begin{theorem}\label{thm:bv}
For every $n\ge2$ and every nonzero $f\in BV(\R^n)$,
\[
 d_a(f)\le C_n\sqrt{\delta_a(f)}.
\]
The exponent $1/2$ is best possible.
\end{theorem}

Theorems~\ref{thm:profile} and~\ref{thm:bvprofile} below give exact variational formulas for the optimal asymptotic coefficients. In particular, passing to arbitrary signed functions leaves the coefficient in the functional problem unchanged from that on smooth convex indicators.
The joint estimate \eqref{joint} is useful when the power in the projection average varies. Theorem~\ref{thm:transition} identifies precisely how the best global estimate relative to balls degenerates as the affine exponent is approached.

\subsection{The role of radial gaps}

Suppose $E$ is close in measure to $B$. A positive perturbation on one ray can change the shadow on many adjacent rays. For a smooth radial graph one can maximize the projected radius over these rays. A Borel set may have many gaps on each ray, and filling the gaps first can change the volume by more than the deficit.

We recover the graph from the projections themselves. If $u\in H$ and $v\in H^\perp$ are unit vectors, projection sends the direction $u\cos t+v\sin t$ to $u$ with radial factor $\cos t$. Following the same arc in $N$ steps incurs the smaller radial loss $1-\cos^N(t/N)$. We use the two paths to the same direction to count holes below occupied points. The estimate becomes effective once a radial second moment is controlled, which we obtain by applying the mean projection inequality after projective changes of variables.

A separate compactness argument supplies the affine coordinates in which this analysis applies. In codimension at least two it uses the marginal energy in Zhao's proof. The optimal changes of coordinates in different projections need not be given by a single ambient linear map. We recover one bounded set carrying nearly all the mass by selecting $n$ scalar constraints from the whole family of projected ellipsoids.

Our companion paper \cite{Shadow} treats the measure of a family of planes containing a member of a given family. For point inputs in real affine space its Theorem~1.3 concerns the arithmetic mean of projection volumes. We use the ball-preserving action in its proofs of the moment estimates and of uniform stability at small volume (Sections~6--7). The boundary analysis in its Section~9 also uses angular displacements. We give direct proofs in point coordinates here. For the negative power in \eqref{def:D}, an ellipsoid may have zero deficit and arbitrarily large mean projection volume. The additional steps are the choice of affine coordinates, strong convergence of the directional first variations and the spectral comparison that absorbs their squared norm. These steps yield control of the projection densities themselves in \eqref{joint}.

\section{Projection measures and compactness of marginals}

Write $p=n-k$. For each $H$, $P_HE^{(1)}$ agrees with $S_H(E)$ up to $k$-dimensional null sets, where $E^{(1)}$ is the set of density-one points. Indeed, Fubini gives the inclusion of almost every point of $S_H(E)$ in $P_HE^{(1)}$. Conversely, if $x\in E^{(1)}$, test the density at $x$ with products of balls of radius $r$ in $H$ and $H^\perp$. The fraction of the base with zero fiber tends to zero. Thus $P_Hx$ is a density-one point of $S_H(E)$.
This proves the hyperplane version of \eqref{known} from Abas's result. It also gives, with $\chi=\ind_{E^{(1)}}$ and $\psi(H,y)=\ind_{S_H(E)}(y)$,
\begin{equation}\label{incident}
 \psi(H,y)\ge\chi(y+z)\quad\text{for every }z\in H^\perp
 \quad\text{for a.e. }(H,y).
\end{equation}
The simultaneous assertion in $z$ will allow us to choose the point on the fiber as a function of $(H,y)$. All integrations use completed measures. The marginals admit Borel representatives by integration in local frames, and the ordinary projections are jointly universally measurable by the analytic-set theorem.

For $T\in SL(n)$ let $H'=T^{-\mathsf T}H$ and $J=|\det(T^{-\mathsf T}|_H)|$, where the determinant denotes a volume factor. Then
\begin{equation}\label{covariance}
 dH'=J^{-n}dH,\qquad m_{TE}(H')=J^{-1}m_E(H).
\end{equation}
Indeed, the derivative on the tangent maps $H\to H^\perp$ acts on the left by the quotient map and on the right by the inverse restriction. In general the Grassmannian Jacobian of $L$ at a $k$-plane is $|\det L|^k|\det(L|_H)|^{-n}$. The map $P_{H'}T|_H$ is dual to the inverse of $T^{-\mathsf T}|_H$, and $T$ maps parallel fibers bijectively onto parallel fibers. The same law holds for ordinary projections. Together with translation, reflection and dilation this proves the affine invariance of \eqref{def:D} and $\alpha$. Henceforth we generally take $V(E)=1$.

We record two consequences of the projection identity. For any set $A$ of finite measure,
\begin{equation}\label{riesz}
 \int_{G(n,k)}\!\!\int_H g_{A,H}^2
 =c_{n,k}\iint_{A\times A}|x-y|^{-k}\,dx\,dy
 \le C_{n,k}|A|^{2-k/n}.
\end{equation}
Expand the square, integrate in one point and in its displacement in $H^\perp$, then average the displacement in polar coordinates. The bound follows by replacing $A$ at each point by a centered ball of equal volume.
For bounded functions $f_i$ supported in a fixed ball and converging weakly in $L^2$ to $f$, the corresponding marginals satisfy
\begin{equation}\label{compact-marginal}
 \int\!\!\int_H |g_{f_i,H}-g_{f,H}|^2
 =c'_{n,k}\int_{\R^n}|\widehat f_i(\xi)-\widehat f(\xi)|^2|\xi|^{-p}\,d\xi\longrightarrow0 .
\end{equation}
Here $g_{f,H}$ is defined by integrating $f$ along the fibers. The identity follows from Plancherel and polar coordinates. Use bounded convergence at frequencies $|\xi|\le R$ by weak convergence on the fixed ball, and the uniform $L^2$ bound at larger frequencies.

We use repeatedly the superadditivity of $N(b)=(\int b^{-n})^{-1/n}$ on positive functions, allowing $+\infty$ by limits. For sums this follows by applying convexity of $t^{-n}$ to the normalized terms with weights proportional to $N(b)$. The same proof gives
\begin{equation}\label{reverse}
 N\left(\int b_t\,dt\right)\ge\int N(b_t)\,dt
\end{equation}
by restriction to finite positive weights and monotone limits.

\section{Compactness up to affine maps}

\begin{proposition}\label{compactness}
If $V(E_i)=1$ and $D_k(E_i)\to0$, a subsequence converges in measure to $B$ after volume-preserving affine maps.
\end{proposition}

\subsection{Near minimizers of the marginal energy}

Assume first $p\ge2$. Put $s=p/2$ and
\[
 \mathcal J(u)=\int_{\R^k}|2\pi\xi|^{p}|\widehat u(\xi)|^2\,d\xi
\]
with Fourier kernel $e^{-2\pi i x\cdot\xi}$. We use the following two estimates of Zhao \cite[Lemmas~2--3 and (4)]{Zhao}. With $c=(2\pi)^p k\kappa_k/(n\kappa_n^2)$,
\begin{align}
 \mathcal J(u)&\ge c\left(\int u\right)^2
        \left(\frac{|\{u>0\}|}{\kappa_k}\right)^{-n/k},
               &&0\le u\in H^s(\R^k),\label{torsion}\\
 b_E(H)&=\frac{1}{c\kappa_n^2}\inf_{L\in SL(H)}
         \mathcal J(g_{E,H}\circ L),&
 \int b_E^k\,dH&\le1\quad (V(E)=1).\label{mean-energy}
\end{align}
In \eqref{torsion} the mass and positivity volume are finite and positive. Equality occurs precisely for the caps $c_0(R^2-|x-x_0|^2)_+^s$. Almost every marginal in \eqref{mean-energy} belongs to $H^s(H)$, and $b_E\ge m_E^{-n/k}$. The infimum is measurable by using a countable dense family in local frames.

\begin{lemma}\label{cap-compact}
Let $u_i\ge0$ have mass one, $|\{u_i>0\}|=\kappa_k$ and $\mathcal J(u_i)\to c$. Up to translations and a subsequence, $u_i$ converges in $L^1$ to the mass-one cap of radius one.
\end{lemma}
\begin{proof}
The sequence is bounded in $H^s$, by the mass bound at low frequencies, and $\|u_i\|_2\ge\kappa_k^{-1/2}$. Smoothing at a sufficiently small fixed scale by a nonnegative compactly supported smooth probability kernel changes each function by less than half this lower bound in $L^2$, using the uniform gradient bound. The smoothed functions have mass one, hence their suprema are bounded below. Translate so a fixed ball contains a fixed positive mass. Passing to a subsequence gives a nonzero weak $H^s$ limit $u$ with local strong $L^2$ and a.e. convergence.

Write $a=\int u$, $v=|\{u>0\}|/\kappa_k$, both in $(0,1]$ by Fatou. The energy splits as
\[
 \mathcal J(u_i)=\mathcal J(u)+\mathcal J(u_i-u)+o(1).
\]
Let $\eta_R(x)=\eta(x/R)$ with smooth $0\le\eta\le1$, zero on the unit ball and one outside twice that ball. For $R\ge1$,
\[
 \mathcal J(\eta_R z)^{1/2}\le \mathcal J(z)^{1/2}+ C R^{-1}\|z\|_{H^s}.
\]
Indeed, commute the multiplier $|2\pi\xi|^s$ past $1-\eta_R$. The difference of symbols is bounded by $C(|\xi-\zeta||\zeta|^{s-1}+|\xi-\zeta|^s)$, so Young's inequality and scaling prove the bound. Also $\|\eta_R u\|_{H^s}\to0$ by smooth approximation and the uniform multiplier bound.

Now $\int\eta_R u_i\to1-\int(1-\eta_R)u$, and the upper limit of the positivity volumes divided by $\kappa_k$ is at most $1-|\{u>0\}\cap RB^k|/\kappa_k$. Apply \eqref{torsion} to $\eta_R u_i$ and bound its energy from above by cutting off $u_i-u$ and $u$ separately. Sending $i\to\infty$ and then $R\to\infty$ yields, with the usual limiting convention at $v=1$,
\[
 1\ge\frac{a^2}{v^{n/k}}+\frac{(1-a)^2}{(1-v)^{n/k}}
 \ge\frac1{v^{n/k}+(1-v)^{n/k}} .
\]
Since $n/k>1$, we have $v=a=1$. Equality in \eqref{torsion} identifies $u$. Equality of masses and a.e. convergence give $L^1$ convergence.
\end{proof}

\subsection{A common bounded region from separate projected ellipsoids}

Write $m_i=m_{E_i}$ and $b_i=b_{E_i}$. We have
\[
 0\le\int(b_i^k-m_i^{-n})\,dH\le D_k(E_i)\to0 .
\]
Consequently there are sets of good planes on which $m_i<\infty$ and $b_i m_i^{n/k}=1+o(1)$ uniformly, with $\int_{\rm good}m_i^{-n}\to1$. For example, discard the planes where the ratio of the two integrands $b_i^k/m_i^{-n}$ exceeds $1+\sqrt{D_k(E_i)}+1/i$.

On each good plane choose an almost minimizing linear map in \eqref{mean-energy}, with relative error at most $1/i$. Rescale to mass one and positivity volume $\kappa_k$. The quotient in \eqref{torsion} is invariant under this rescaling. Lemma~\ref{cap-compact}, applied by contradiction to any exceptional sequence of good planes, supplies ellipsoids $D_H\subset H$ of volume $2^k\kappa_k m_i(H)$ with
\begin{equation}\label{projected-tight}
 |E_i\cap P_H^{-1}(D_H)|\ge(1-o(1))\kappa_n
\end{equation}
uniformly. We used the ball of radius two about the limiting cap center. No measurable selection of these ellipsoids is required.

Let $K$ be the intersection of the closed cylinders defined by the centered translates of these ellipsoids. For every good $H$, $m_{K\cap RB}(H)\le2^k m_i(H)$. Applying \eqref{known} to $K\cap RB$ and letting $R$ increase gives $|K|\le C$. Write $K=\bigcap_{\ell}\{|\ell(x)|\le1\}$ using the linear forms of all defining slabs. For fixed $i$ these forms have bounded norm. Indeed, choose a ball containing three quarters of $E_i$ in measure. Each translated slab contains at least three quarters by \eqref{projected-tight}, so its width is bounded below by a positive number depending on that ball. Thus $K$ has interior, and finite volume forces the forms to span.

Choose $n$ of the forms with absolute determinant at least half the supremum. Every other form is a linear combination of them with coefficients bounded by two, by Cramer's rule. The associated centered parallelepiped therefore lies in $2nK$. Its translate obtained from the original $n$ slab centers has volume bounded above by a dimensional constant and contains all but $o(1)$ of $E_i$ by \eqref{projected-tight}. A volume-preserving affine map makes it a cube in a fixed ball.

Take a weak $L^2$ limit $f$ of the indicators inside that ball. Then $0\le f\le1$ and $\int f=\kappa_n$. By \eqref{compact-marginal}, a subsequence satisfies
\[
 m_{\{f>0\}}(H)\le\liminf_i m_i(H)
\]
for a.e. $H$, using Fatou on positivity sets. All $m_i$ in these coordinates are bounded below by a common positive number, by the mass in the fixed ball and the bounded lengths in each of its fiber directions. Consequently
\[
 1\le\int m_{\{f>0\}}^{-n}\le V(\{f>0\})^{-k}\le1 .
\]
This forces $f$ to be an ellipsoid indicator by \eqref{known}. Weak convergence to an indicator with full mass implies convergence in measure, proving Proposition~\ref{compactness} for $p\ge2$.

\subsection{Hyperplanes and loss of mass at infinity}

Let $k=n-1$. Applying the weighted comparison of Abas \cite[(23)]{Abas} to $E_i^{(1)}$ with weight $m_i^{-n-1}$ supplies a centrally symmetric convex body $Z_i$ of normalized volume one satisfying
\begin{equation}\label{zonoid}
 \int m_i^{-n-1}m_{Z_i}\le\int m_i^{-n}.
\end{equation}
The weight is bounded for each $i$ by considering a bounded subset of positive volume, and the integral on the right is positive for large $i$. By \eqref{covariance}, the inequality survives a simultaneous volume-preserving linear change. Put the $Z_i$ in John's position with volume fixed, so $cB\subset Z_i\subset CB$ after centering. Hence $c'\le m_{Z_i}\le C'$.

With $a=m_{Z_i}$ and $x=m_i^{-1}$ the strictly convex function
\[
 a^{-n}+na x^{n+1}-(n+1)x^n
\]
of $x^n$ is nonnegative and vanishes just at $x=1/a$. Its integral is at most $1-\int m_i^{-n}$ by \eqref{zonoid} and \eqref{known}. Thus $m_i$ is bounded above by a fixed constant on a set of directions of measure tending to one. In particular this holds on a set of measure at least $1/2$.

We give the compactness argument since a bound on the measure of a projection leaves open the possibility that its pieces move arbitrarily far apart. If $A\subset E_i$ and $V(A)\ge\eta>0$, Cauchy--Schwarz on the bounded projections gives
\[
 \int\!\!\int_H g_{A,H}^2\ge c\eta^2 .
\]
In \eqref{riesz} the contributions of distances below $r$ and above $R$ are at most $Cr^{n-k}$ and $CR^{-k}$, respectively. Restricting to the intervening distances shows that some ball of radius $R_\eta$ contains $A$-mass at least $c_\eta>0$.

After translation to such a ball and passage to a subsequence we get a nonzero local weak $L^2$ limit $f_1$ of the indicators. We detail the iteration. Suppose $f_1,\ldots,f_j$ have been extracted at centers whose pairwise distances tend to infinity. Write $t_l=\int f_l/\kappa_n$. Disjoint fixed-radius balls give $\sum_{l\le j}t_l\le1$. If the inequality is strict, take balls about those centers with radii tending to infinity sufficiently slowly to be disjoint and to capture in total $\kappa_n\sum_{l\le j}t_l+o(1)$. Such radii follow by local weak convergence on each integer ball. Apply the preceding argument to the complement in $E_i$ with $\eta=(1-\sum_{l\le j}t_l)/2$. The new center diverges from the others, and a further local weak limit captures a positive mass. The lower bound can be taken uniform when the uncaptured mass stays above any fixed positive threshold, by taking $\eta$ on a dyadic scale. Thus, on a diagonal subsequence if necessary, $\sum_l t_l=1$.

For a.e. $H$ the projected centers separate pairwise on a further subsequence. Indeed, for a diverging vector its projected length tends to infinity in probability, so a diagonal selection works for the countably many pairs. Apply \eqref{compact-marginal} to each translated indicator restricted to each fixed integer ball, passing to a common subsequence. The corresponding projected balls for any finite list are eventually disjoint. Fatou on these projected balls and monotone convergence in their radii give
\[
 \liminf_i m_i(H)\ge\sum_l m_{\{f_l>0\}}(H)
 \quad\text{for a.e. }H.
\]
The first concentration ball bounds $m_i$ away from zero uniformly. Reverse Fatou, \eqref{reverse} and \eqref{known} now yield
\[
 1\ge N\left(\sum_l m_{\{f_l>0\}}\right)
 \ge\sum_l V(\{f_l>0\})^{k/n}\ge\sum_l t_l^{k/n}.
\]
Since $k/n<1$, exactly one profile occurs, with $t_1=1$. The equalities again force an ellipsoid indicator and convergence in measure. This finishes Proposition~\ref{compactness}.

\section{Truncation and the radial moment}

We now work along a sequence with $V=1$ and $0<D=D_k(E)\to0$, after the normalization of Proposition~\ref{compactness}. We suppress sequence indices. Constants may depend on $n,k$. The notation $o(1)$ always refers to this sequence unless specified otherwise.

\begin{lemma}\label{trim}
One can discard a set of normalized volume $o(D)$ and apply a further affine map tending to the identity so that the new sets satisfy
\begin{equation}\label{normal}
 V(E)=1,\quad |E\triangle B|\to0,\quad E\subset(1+o(1))B,\quad
 \int_E x\,dx=0,\quad \int_E xx^{\mathsf T}dx=\lambda I
\end{equation}
for some $\lambda>0$. The new deficit is at most $D+o(D)$, and the change in $\alpha$ is $o(D)$.
\end{lemma}
\begin{proof}
Put $a_R=V(E\setminus RB)$, $m_R=m_{E\cap RB}$, for $1\le R\le3/2$. Then $c\le m_R\le C$ uniformly by the mass in $B$. From \eqref{known},
\begin{equation}\label{tail-upper}
 \int\min(m_E-m_R,1)
 \le C\int(m_R^{-n}-m_E^{-n})
 \le C\big((1-a_R)^{-k}-1+D\big)\le C'(a_R+D).
\end{equation}
For $0<h<1/2$ put $A=E\setminus(R+h)B$. Each $x\in A$ satisfies $|P_Hx|>R$ with probability at least $c h^{p/2}$, since $|P_Hx|^2/|x|^2$ has the beta law with parameters $k/2,p/2$.
The total marginal mass of $A$ beyond radius $R$ is therefore at least $ch^{p/2}|A|$.
If directions with $m_E-m_R\ge1$ account for half of this lower bound, they have measure at least $c'h^{p/2}$. Otherwise Cauchy--Schwarz in the remaining directions, followed by \eqref{riesz}, gives
\[
 c h^p |A|^2\le
 \left(\kappa_k\int\min(m_E-m_R,1)\right) C|A|^{2-k/n}.
\]
Here the part of $S_H(A)$ outside $RB$ is disjoint from the core projection. In both cases \eqref{tail-upper} implies
\begin{equation}\label{tail-rec}
 a_{R+h}\le C\big((a_R+D)h^{-p}\big)^{n/k}.
\end{equation}
Starting with $R=1$, choose $h=(a_R+D)^{1/(2n)}$. The exponent on $a_R+D$ becomes $(n+k)/(2k)>1$. While $a_R>D$ the tail decreases by at least a factor of two, for all large sequence indices. The radii increase by a total of $O(a_1^{1/(2n)})=o(1)$. Once $a_R\le D$, one more step leaves mass $o(D)$.

Discard this tail. By monotonicity of the projections, deleting normalized volume $b$ raises the deficit by at most $1-(1-b)^k$. Equal-volume comparison ellipsoids can be adjusted by homotheties at volume cost $\kappa_n b$ in either direction. Thus the change in $\alpha$ is $O(b)$. The retained sets are uniformly bounded and converge to $B$ in measure. Restoring the volume, centering at the centroid and making the covariance scalar by its determinant-normalized inverse square root require affine maps tending to the identity.
\end{proof}

For the rest of the local argument assume \eqref{normal}. Write $r$ for radial distance, $\chi_0=\ind_{\{r<1\}}$, and set
\[
 d\nu_n=r^{n-1}dr\,d\sigma(u),\qquad
 d\nu_k=r^{k-1}dr\,d\sigma_H(u)\,dH ,
\]
where $\sigma_H$ is uniform on the unit sphere of $H$. We use $\chi(r,u)=\chi(ru)$ and $\psi(r,u,H)=\psi(H,ru)$ as in \eqref{incident}. Define
\begin{align}
 M&=\int(\psi-\chi_0)\,d\nu_k=\frac{\int m_E\,dH-1}{k},\label{def:M}\\
 X&=\int(r^2-1)(\chi-\chi_0)\,d\nu_n,\qquad
 Y=\int(r^2-1)(\psi-\chi_0)\,d\nu_k .\label{def:XY}
\end{align}
All are nonnegative. For $M$ this follows by Jensen and \eqref{known}. Moreover $m_E\to1$ uniformly. The upper bound follows from containment, and for each $a<1$ a missing fiber at distance below $a$ costs at least $\kappa_p(1-a^2)^{p/2}$ of missing fiber volume inside $B$. Letting $a\uparrow1$ gives the lower bound. Hence $M,X,Y\to0$, using also the outer containment.

\subsection{An upper bound on the projected moment}

\begin{lemma}\label{moment-upper}
Under \eqref{normal}, $Y\le X+o(X+M)$.
\end{lemma}
\begin{proof}
Fix $0<a<1$. Put $A=((1+a)/2)B\setminus E$, so $|A|\le C_a X$. On a missing fiber at radius $r<a$, the marginal $g_{A,H}$ is bounded below by a positive constant depending on $a$. By \eqref{riesz} the missing projections at $r<a$ have $\nu_k$-measure $O_a(X^{2-k/n})=o_a(X)$.
On $a\le r<1$ use $\psi\ge\chi$ from \eqref{incident} and $r^{k-1}\le a^{-p}r^{n-1}$. This part of $Y$ is at most $a^{-p}$ times the corresponding part of $X$.

To bound the part above one, note that
\[
 0\le\int_{r\ge a}(\psi-\chi)\,d\nu_k\le M+O_a(X)+o_a(X).
\]
Indeed the integral with $\psi-\chi_0$ is $M+o_a(X)$. In the integral with $\chi-\chi_0$, replacing $r^{k-1}$ by $r^{n-1}$ costs $O_a(X)$, since $|r^{-p}-1|\le C_a|r^2-1|$. The resulting integral is nonnegative by volume normalization, because only holes have been omitted. Above one, the excess $\psi-\chi$ thus contributes $o_a(M+X)$ to $Y$ by the outer containment. The part contributed by $\chi$ there is at most the corresponding part of $X$. Let $a\uparrow1$ after taking the upper limit.
\end{proof}

\subsection{Projective changes preserving the ball}

For a unit vector $v$ and small real $t$, put $c_t=\cosh t$, $s_t=\sinh t$. On homogeneous coordinates use
\[
 T_t=\begin{pmatrix} I+(c_t-1)vv^{\mathsf T}&s_t v\\
 s_t v^{\mathsf T}&c_t\end{pmatrix}.
\]
The induced projective map preserves $B$ since $T_t$ preserves the form $|x|^2-z^2$ on $\R^n\times\R$. It is regular on $2B$ for sufficiently small $|t|$.

\begin{lemma}\label{jac}
On affine $j$-planes $U+y$, $y\perp U$, with invariant measure $dU\,dy$, the Jacobian is
\begin{equation}\label{jac-formula}
 J_j(t,v;U,y)=
 \left((c_t+s_t v\cdot y)^2+(|y|^2-1)s_t^2|P_Uv|^2\right)^{-(n+1)/2}.
\end{equation}
For $j=0$ this is the point Jacobian. Averaging its second derivative at zero gives
\begin{equation}\label{jac-second}
 \E_v J_j''(0,v;U,y)=\frac{n+1}{n}\big((n-j+2)|y|^2-(n-j)\big).
\end{equation}
\end{lemma}
\begin{proof}
Lift the affine plane to the span of $(y,1)$ and $(u_l,0)$ for an orthonormal basis $u_1,\ldots,u_j$ of $U$. Haar measure on these $(j+1)$-planes in $\R^{n+1}$ is proportional to $(1+|y|^2)^{-(n+1)/2}dU\,dy$. Indeed $1/(1+|y|^2)$ is the squared projection length of the last axis and has beta parameters $(j+1)/2,(n-j)/2$. Rotational invariance fixes the other variables.

Let $Z$ be the wedge of the lifted basis, starting with $(y,1)$. Then $|Z|^2=1+|y|^2$. Write $T_t Z$ for the induced action on wedges. Contract $T_t Z$ with the last coordinate covector to obtain a horizontal $j$-vector $\beta$. For the image plane with offset $y'$, $|T_t Z|=|\beta|\sqrt{1+|y'|^2}$, by using an adapted basis again. Combining the chart densities and the Grassmannian Jacobian in \eqref{covariance} in ambient dimension $n+1$ leaves $|\beta|^{-n-1}$.

Equivalently, first contract $Z$ with the covector $(s_t v,c_t)$ and then apply $T_t$. The basis in $Z$ is orthogonal for the preserved indefinite form, with squared lengths $|y|^2-1,1,\ldots,1$. On the exterior power use the determinant of pairings, which is Euclidean on horizontal vectors. The squared norm after contraction is therefore $(c_t+s_t v\cdot y)^2+(|y|^2-1)s_t^2\sum_l(v\cdot u_l)^2$. This proves \eqref{jac-formula}. Differentiate using $\E(v\cdot y)^2=|y|^2/n$ and $\E|P_Uv|^2=j/n$ to obtain \eqref{jac-second}.
\end{proof}

\begin{proposition}\label{moment}
Under \eqref{normal}, $X+Y\le C M$ along the sequence for all sufficiently large indices.
\end{proposition}
\begin{proof}
In view of \eqref{known} and Jensen, the inequality for mean projections applied after $T_t$ reads
\begin{equation}\label{boost}
 F(t,v)=\int\psi J_p\,d\nu_k-
 \frac1k\left(n\int\chi J_0\,d\nu_n\right)^{k/n}\ge0 .
\end{equation}
Here $U=H^\perp$ in $J_p$. Each plane hitting the bounded set in positive fiber measure is carried to such a plane for the transformed set, and conversely. Indeed, the projective map and its inverse restrict to smooth nonsingular maps on the relevant parts of the planes. Thus the Jacobian applies even if a plane extends beyond the chart. For the ball the expression vanishes identically.

Write $\overline F=\E_v F$. We have $\overline F(0)=M$. By centering, the input volume has zero first derivative for every $v$. Subtracting the reference balls in \eqref{jac-second} gives
\[
 \overline F''(0)=\frac{n+1}{n}
 \big((k+2)Y+2M-(n+2)X\big).
\]
On a fixed small interval the third derivative of $\overline F$ is $O(M+X+Y)$. To see this, subtract the ball in each integral in \eqref{boost}. The averaged Jacobian and its first three derivatives are smooth radial functions, uniformly Lipschitz in $r^2$ on the bounded range by rotation invariance and smoothness. Their integrals against the signed differences are bounded by $C(M+X+Y)$ after subtraction of the boundary value. Before averaging, the difference in the input integral and its first three derivatives are $O(\sqrt X)$, since the measure of $\{ |r^2-1|\le\sqrt X\}$ is $O(\sqrt X)$ and the remainder is controlled by $X/\sqrt X$. The terms beyond the linear term in the power in \eqref{boost} thus contribute $O(X)$ through three derivatives.

If $M=o(X+Y)$ on a subsequence with $X+Y>0$, use $\overline F(t)+\overline F(-t)\ge0$, divide by $t^2(X+Y)$ and take the lower limit, then $t\to0$. We obtain
\[
 (k+2)Y\ge(n+2)X-o(X+Y).
\]
This contradicts Lemma~\ref{moment-upper} since $k<n$.
\end{proof}

\section{A limiting graph for the rescaled boundary}

Let $\eps=\sqrt M>0$, omitting the case $M=0$ in which equality already holds. Use probability measure on the flag $(u,H)$, with $H$ uniform and $u$ uniform on its unit sphere. Its $u$-marginal is $\sigma$. Put
\begin{equation}\label{def:A}
 A_i(u)=\frac1\eps\int_0^\infty(\chi(r,u)-\chi_0(r))r^{n-1}\,dr .
\end{equation}
We restore the sequence index on variables whose limits will matter. The bound $X=O(\eps^2)$ implies
\begin{equation}\label{bound-A}
 \|A_i\|_2\le C,\qquad
 \int |A_i|\,d\sigma\le C .
\end{equation}
Indeed, on each ray the square of the absolute difference mass is bounded by a constant times its first absolute moment about $r^2=1$, by the same splitting into a strip and its complement as in Proposition~\ref{moment}.

\begin{proposition}\label{layers}
After passage to a subsequence $A_i\to A$ strongly in $L^1$ and weakly in $L^2$. The function $A$ is orthogonal to spherical harmonics of degrees zero, one and two. With $e_i(w,u)=\chi(e^{\eps w},u)$,
\begin{equation}\label{signed-layer}
 e^{n\eps w}\big(e_i(w,u)-\ind_{\{w<0\}}\big)
 \longrightarrow
 \ind_{\{w<A(u)\}}-\ind_{\{w<0\}}
 \quad\text{in } L^1(dw\,d\sigma).
\end{equation}
\end{proposition}
\begin{proof}
We first compare nearby directions. The averaged excess in the radial measure of the input satisfies
\begin{equation}\label{radial-excess}
 0\le \E_{u,H}\int_0^\infty(\psi(r,u,H)-\chi(r,u))r^{n-1}dr
 \le M+CY=O(\eps^2).
\end{equation}
Indeed, the signed $\chi$ integral relative to the ball is zero, and changing the power of $r$ in the signed $\psi$ integral costs at most $CY$ since $|r^p-1|\le C|r^2-1|$ on $[0,2]$.

Choose $v$ uniformly on the unit sphere of $H^\perp$. The pair $(u,v)$ is a uniform orthonormal pair. Put
\[
 u_t=u\cos t+v\sin t,\qquad b(t)=-\log\cos t\qquad (|t|\le 1/2).
\]
By \eqref{incident}, both $\chi(r,u)$ and $\chi(re^{b(t)},u_t)$ are at most $\psi(r,u,H)$. With $\|\cdot\|_*$ denoting integration of the absolute value against $r^{n-1}dr$ and the uniform orthonormal pair, \eqref{radial-excess} gives
\begin{align}
 \|[\chi(re^{b(t)},u_t)-\chi(r,u)]_+\|_*&\le C\eps^2,\label{positive-step}\\
 \|\chi(re^{b(t)},u_t)-\chi(r,u)\|_*&\le C(\eps^2+t^2).\label{abs-step}
\end{align}
The second bound uses that the signed mass difference is $(\cos^n t-1)/n$.

Take $N$ equal steps along the same great circle, rotating the tangent vector at each step. The pair stays uniform. Each radial substitution costs a factor at most one, giving
\begin{equation}\label{chain}
 \|\chi(re^{Nb(t/N)},u_t)-\chi(r,u)\|_*
 \le C(N\eps^2+t^2/N).
\end{equation}
First integrate in $r$, then take the absolute value. In the ray mass, replacing $\exp(-nNb(t/N))$ by one costs $O(t^2/N)$ on average. Taking $N=\max(1,\lceil |t|/\eps\rceil)$ yields
\[
 \E_{u,v}|A_i(u_t)-A_i(u)|\le C(|t|+\eps).
\]
This gives $L^1$ compactness. In detail, smoothing by a smooth probability kernel depending only on angular distance and supported at distance $\le h$ costs $O(h+\eps)$ in $L^1$. For fixed $h$ the smoothed functions are uniformly bounded and equicontinuous by \eqref{bound-A}. A diagonal subsequence then converges in $L^1$ and weakly in $L^2$. The mean of $A_i$ vanishes. Testing against $u$ and $uu^{\mathsf T}-I/n$ gives $O(X/\eps)$ by inserting the radial factors $r$ and $r^2$ required in \eqref{normal}. These tests give the asserted orthogonality.

It remains to exclude radial gaps at the scale $\eps$. Fix $L>1$. For $0<h\le2L$ take $N=\lceil\eps^{-1/2}\rceil$ and choose $t\ge0$ with
\[
 b(t)-Nb(t/N)=\eps h,\qquad t=O_L(\sqrt\eps).
\]
Such $t$ exists by $b(t)=t^2/2+O(t^4)$ and continuity. Compare the direct step \eqref{positive-step} with the chain \eqref{chain} at this same angle. They end in direction $u_t$ with the two stated radial factors. Substitution of $r e^{Nb(t/N)}$ for $r$ and uniformity of $u_t$ give
\begin{equation}\label{inversion}
 \int\!\!\int_0^\infty [\chi(re^{\eps h},u)-\chi(r,u)]_+ r^{n-1}dr\,d\sigma(u)
 \le C_L\eps^{3/2}.
\end{equation}
The substitution costs a bounded factor since $Nb(t/N)=O_L(\eps^{3/2})$.

In logarithmic coordinates divide \eqref{inversion} by $\eps$ and integrate over $h\in[0,2L]$. On the bounded interval the exponential weight tends uniformly to one, so
\[
 \int\!\iint_{-L<w<z<L}(1-e_i(w,u))e_i(z,u)\,dw\,dz\,d\sigma(u)\longrightarrow0.
\]
For each $u$ rearrange the occupied set on $[-L,L]$ to the interval starting at $-L$ with the same length. Its right endpoint is $a_{i,L}=-L+\int_{-L}^L e_i(w,u)\,dw$. The missing length to the left of this endpoint equals the excess to the right. Their product is bounded by the inner double integral. Hence $e_i-\ind_{\{w<a_{i,L}\}}\to0$ in $L^1$ on this strip.

Finally, the $L^1$ mass of the left side of \eqref{signed-layer} on $|w|>L$ is at most
\begin{equation}\label{tails}
 \frac{X}{\eps(1-e^{-2L\eps})}\le C/L
\end{equation}
for fixed $L$ and sufficiently large indices. Thus $\|a_{i,L}-A_i\|_1\le C/L+o_L(1)$, where $o_L(1)$ tends to zero for each fixed $L$. Apply the rearrangement on an arbitrarily large strip and restrict to any fixed smaller strip. Since the $L^1$ difference of two interval indicators is bounded by the difference of their endpoints, the limit on the smaller strip is $\ind_{\{w<A(u)\}}$. Now \eqref{tails} and $A\in L^1$ yield \eqref{signed-layer} on the whole space.
\end{proof}

\section{The first variation of the projection volumes}

Write
\[
 R_k f(H)=\int_{\sph^{n-1}\cap H} f\,d\sigma_H,\qquad
 B_i(H)=\frac{m_E(H)-1}{k\eps}.
\]
By \eqref{radial-excess} and the same change of radial power,
\begin{equation}\label{first-weak}
 \|B_i-R_k A_i\|_1\le C\eps,\qquad
 \eps\|B_i\|_\infty=o(1),\qquad \|B_i\|_2\le C .
\end{equation}
For the last bound apply the strip estimate of \eqref{bound-A} on the projected rays and use $Y=O(\eps^2)$.

\begin{lemma}\label{spectrum}
On spherical harmonics of odd degree $R_k$ vanishes. On the space $\HH_{2j}$ of spherical harmonics of degree $2j$ the eigenvalue of $R_k^*R_k$ is
\begin{equation}\label{eigen}
 \lambda_j=\frac{(1/2)_j(p/2)_j}{(k/2)_j((n-1)/2)_j},
\end{equation}
where $(a)_j=a(a+1)\cdots(a+j-1)$ and $(a)_0=1$. In particular $R_k$ is compact on $L^2$ for $k\ge2$.
\end{lemma}
\begin{proof}
The operator $R_k^*R_k$ acts by averaging first over $H$ containing the given point and then over its sphere. By rotational invariance it is scalar on each harmonic degree, by the Funk--Hecke formula. To compute the scalar evaluate on the harmonic polynomial $(x_1+i x_2)^{2j}$ at $e_1$. For $H$ containing $e_1$, the even spherical moment on $H$ gives
\[
 R_k\big((x_1+i x_2)^{2j}\big)(H)
 =\frac{(1/2)_j}{(k/2)_j}|P_{H^\perp}e_2|^{2j}.
\]
Indeed the moment for real linear forms extends polynomially to complex coefficients, with the bilinear square of $e_1+iP_H e_2$ equal to $1-|P_H e_2|^2$. The beta moment of the remaining factor gives \eqref{eigen}, with the factor identically one for $k=1$. Odd modes vanish by symmetry. For $k\ge2$ the eigenvalues decrease to zero, as follows from the ratios of consecutive terms, and each eigenspace of fixed degree is finite dimensional.
\end{proof}

\begin{proposition}\label{first-strong}
The subsequence in Proposition~\ref{layers} satisfies $\|B_i-R_k A\|_2\to0$.
\end{proposition}
\begin{proof}
By \eqref{first-weak} we have weak $L^2$ convergence, since $R_k A_i\to R_k A$ in $L^1$. For $k\ge2$, $R_k A_i\to R_k A$ also in $L^2$ by Lemma~\ref{spectrum}. Thus
\[
 \|B_i\|_2^2=\langle B_i,R_k A_i\rangle+o(1)\longrightarrow\|R_k A\|_2^2 ,
\]
using the first two bounds in \eqref{first-weak}.

For $k=1$ the operator is just projection onto even functions, so a concentration argument is needed. Define
\[
 a(u)=n\int_0^\infty\chi(r,u)r^{n-1}dr=1+n\eps A_i(u).
\]
Take the closed convex hull $K$ of zero and all $a(v)^{1/n}v$. Its support function $h$ satisfies, for a.e. $u$,
\begin{equation}\label{envelope}
 a(u)\le h(u)^n\le n\int_0^\infty\psi(r,u,\R u)r^{n-1}dr .
\end{equation}
For every $v$ with $u\cdot v>0$, \eqref{incident} bounds $\chi(r/(u\cdot v),v)$ by $\psi(r,u,\R u)$ outside a common null set of $(r,u)$. Integrate in $r$ and take the supremum over $v$.
By \eqref{radial-excess}, $\int(h^n-a)\le C M$. The hull has volume at least $\kappa_n$ by its radial lower bound, and $K\subset (1+o(1))B$, whence $h\to1$ uniformly. For the latter assertion, a fixed deficiency of support would cut off a cap of volume bounded below.

The mixed-volume formula and the Alexandrov--Fenchel inequalities \cite[Chs.~5 and~7]{Schneider} give
\[
 1\le V(K)^{2/n}
 \le\frac{V_{\rm mix}(K,K,B[n-2])}{\kappa_n}
 =\int h^2-\frac{1}{n-1}\int|\nabla h|^2 .
\]
Here $B[n-2]$ denotes $n-2$ copies of $B$ and $\nabla$ is the spherical gradient. For smooth support functions the identity is obtained by integrating $h(\Delta h+(n-1)h)/(n-1)$, and approximation by rotation averages gives it for Lipschitz support functions. Since $\int h^2\le(\int h^n)^{2/n}\le1+O(M)$, the functions $(h^n-1)/(n\eps)$ are bounded in $H^1$. The $L^2$ bound follows also from \eqref{bound-A} and the bounded nonnegative difference $h^n-a$ with integral $O(M)$.

Their even parts differ from $B_i$ by $O(\eps)$ in $L^1$ by \eqref{first-weak} and \eqref{envelope}, and by $o(1/\eps)$ in $L^\infty$ by uniform convergence of $h$ and $m_E$. Thus the difference tends to zero in $L^2$. Compact Sobolev embedding into $L^2$ proves the claim.
\end{proof}

The negative power defining the affine deficit now has a full second-order expansion. From \eqref{def:M}, $\int (m_E-1)=k\eps^2$. Taylor's formula, using $\|m_E-1\|_\infty\to0$, yields
\begin{equation}\label{affine-expansion}
 \frac{D_k(E)}{nk\eps^2}
 =1-\frac{(n+1)k}{2}\|R_k A\|_2^2+o(1).
\end{equation}

\section{The second variation for arbitrary sets}

For real $a\in H^1(\sph^{n-1})$ write
\begin{align}
 \Q_0(a)&=\frac{p}{2(n-1)}
 \big(\|\nabla a\|_2^2-(n-1)\|a\|_2^2\big),\label{Q0}\\
 \Q_k(a)&=\Q_0(a)-\frac{(n+1)k}{2}\|R_k a\|_2^2.\label{Qk}
\end{align}
Here the subscript zero labels the unweighted expression for this fixed $k$. The following lower bound allows us to use the spherical spectrum in \eqref{affine-expansion}.

\begin{proposition}\label{second}
The limit in Proposition~\ref{layers} satisfies $A\in H^1(\sph^{n-1})$ and $\Q_0(A)\le1$.
\end{proposition}
\begin{proof}
We localize the boundary before changing the radial power from $n-1$ to $k-1$. This avoids any need for convergence of the rescaled second moments.

\paragraph{Two spherical cuts.}
For a point indicator $\xi$ and a family of projection indicators $\zeta$, put
\[
 F(\xi,\zeta)=\int(\zeta-\chi_0)\,d\nu_k-\int(\xi-\chi_0)\,d\nu_n .
\]
Whenever the family includes the positive-fiber projections up to null sets, Jensen and \eqref{known} imply
\begin{equation}\label{phi}
 F(\xi,\zeta)\ge \phi(v)-\phi(1),\quad
 \phi(v)=v^{k/n}/k-v/n,\quad v=n\int\xi\,d\nu_n .
\end{equation}
Equality holds for a ball and its projections. Fix $L>1$, $s=e^{-L\eps}$ and $t=e^{L\eps}$. Take the middle pair $\xi,\zeta$ equal to $\chi,\psi$ on $s<r<t$, one below $s$ and zero above $t$. The other pairs are obtained by intersecting both sets with the balls of radius $s$ and by taking their unions with the balls of radius $t$, respectively. Both satisfy \eqref{phi}. Adding the three pairs counts the original pair plus the two ball pairs.

Write $a=V(sB\setminus E)$ and $b=V(E\setminus tB)$. Subtracting the contributions of the balls and using \eqref{phi} gives
\begin{align*}
 M &\ge F(\xi,\zeta)+\phi(s^n-a)-\phi(s^n)+\phi(t^n+b)-\phi(t^n)\\
   &\ge F(\xi,\zeta)-
    \frac{(s^{-p}-1)a+(1-t^{-p})b}{n}-C(a^2+b^2).
\end{align*}
By \eqref{signed-layer}, $(a+b)/(n\eps)\to T_L=\int (|A|-L)_+\,d\sigma$. In particular the total possible loss divided by $\eps^2$ has upper limit at most
\begin{equation}\label{cut-loss}
 pL T_L+C' T_L^2\longrightarrow0\quad(L\to\infty)
\end{equation}
since $A\in L^2$.

\paragraph{A tilted test on each fiber.}
Let $W(u)$ be a smooth tangent vector field. For $u\in H$ put
\[
 Z=P_{H^\perp}W(u),\qquad c=(1+\eps^2|Z|^2)^{-1/2},
 \qquad u'=c(u+\eps Z).
\]
The projection of $(r/c)u'$ is $ru$, so \eqref{incident} implies
\[
 \zeta(r,u,H)\ge \xi(r/c,u') .
\]
This remains true across the two cuts since $r/c\ge r$. After radial substitution it follows that
\begin{equation}\label{tilt}
 \int(\zeta-\chi_0)\,d\nu_k
 \ge \E_{u,H}\left[\frac{c^k-1}{k}+c^k d_i(u')\right],\qquad
 d_i(u)=\int_0^\infty(\xi(r,u)-\chi_0(r))r^{k-1}dr .
\end{equation}
Write $\gamma=p/(n-1)$. Then $\E[Z\mid u]=\gamma W(u)$ and $\E|Z|^2=\gamma\|W\|_2^2$ by rotational invariance in $u^\perp$. The pushforward of the flag measure under $(u,H)\mapsto u'$ has density
\begin{equation}\label{angular-density}
 1-\eps\gamma\divs W+O_W(\eps^2)
\end{equation}
with respect to $\sigma$, uniformly on the sphere. Indeed, lift this map to the flag manifold by sending $H$ to $(H\cap u^\perp)\oplus\R u'$. For small $\eps$ this is a smooth diffeomorphism, being smoothly close to the identity on a compact manifold. Its density is smooth in $\eps$ even after integration along the compact fibers. Testing the first derivative on smooth functions $f$ gives $\int\gamma\nabla f\cdot W$, proving \eqref{angular-density} by integration by parts.

Let $A_L=\max(-L,\min(A,L))$. By \eqref{signed-layer}, $d_i/\eps\to A_L$ in $L^1$, with $\|d_i\|_\infty=O_L(\eps)$. Also
\begin{align*}
 &\frac1{\eps^2}\int\!\!\int_0^\infty
 (\xi-\chi_0)(r^{k-1}-r^{n-1})\,dr\,d\sigma\\
 &\qquad=
 \int\!\int_{-L}^L(e_i-\ind_{\{w<0\}})
       \frac{e^{k\eps w}-e^{n\eps w}}{\eps}\,dw\,d\sigma
 \ \longrightarrow\ -\frac p2\|A_L\|_2^2 .
\end{align*}
The identity uses $r=e^{\eps w}$, and the difference quotient tends uniformly to $-pw$ on this interval. Thus \eqref{tilt}--\eqref{angular-density} give
\[
 \liminf_i\frac{F(\xi,\zeta)}{\eps^2}
 \ge\gamma\left(-\int A_L\divs W-\frac12\|W\|_2^2\right)
             -\frac p2\|A_L\|_2^2 .
\]
Since $M/\eps^2=1$, \eqref{cut-loss} allows $L\to\infty$. The resulting bound holds for every smooth $W$. Scaling $W$ by arbitrary real numbers shows that $W\mapsto-\int A\divs W$ is bounded in $L^2$. Its representing vector field is the weak gradient of $A$. Taking the supremum over $W$ gives exactly $\Q_0(A)\le1$.
\end{proof}

\subsection{The sharp comparison with the mean excess}

Let $\mathcal X$ be the real subspace of $H^1(\sph^{n-1})$ orthogonal in $L^2$ to $\HH_0\oplus\HH_1\oplus\HH_2$. On $\mathcal X$, $\Q_0$ is positive definite and equivalent to the squared $H^1$ norm, since the spherical eigenvalues in degree $l$ are $l(l+n-2)$. By Lemma~\ref{spectrum} the odd modes contribute nothing to $\|R_ka\|_2^2$, and among even degrees at least four the eigenvalues $\lambda_j$ are nonincreasing. The largest ratio of the subtracted term in \eqref{Qk} to $\Q_0$ is thus attained in degree four. Substitution of $\lambda_2$ yields
\begin{equation}\label{gap}
 \frac{(n+1)k}{2}\|R_k a\|_2^2\le \theta_{n,k}\Q_0(a),\qquad
 \theta_{n,k}=\frac{p+2}{(k+2)(n+3)}<1,\qquad a\in\mathcal X .
\end{equation}
Consequently, under \eqref{normal}, \eqref{affine-expansion} and Proposition~\ref{second} imply
\begin{equation}\label{sharp-comparison}
 \liminf_{M\to0^+}\frac{D_k(E)}{nkM}\ \ge\ 1-\theta_{n,k}.
\end{equation}
This is a sequential statement under \eqref{normal}. Indeed any sequence realizing the lower limit admits the subsequence used above. The coefficient will be attained asymptotically by perturbations in degree four.

\begin{proof}[Proof of the estimates in Theorem~\ref{thm:affine}]
The two terms in \eqref{joint} are affine invariant by \eqref{covariance}. Their sum is at most four by \eqref{known}, and the zero-deficit case follows from the equality characterization. If \eqref{joint} failed, we could therefore take a sequence of vanishing positive deficits on which the best ratio tends to infinity. Apply Proposition~\ref{compactness} and Lemma~\ref{trim}. For the resulting normalized sets, the strip bound gives $|E\triangle B|\le C\sqrt X$. Moreover, since $m_E\to1$ uniformly, \eqref{first-weak} implies $\|\sqrt{X_E}-1\|_2\le C\sqrt M$. Proposition~\ref{moment} and \eqref{sharp-comparison} control both errors by $C\sqrt{D_k(E)}$. If $M=0$, equality in Jensen gives $m_E=1$ a.e., and \eqref{known} with \eqref{normal} gives the centered ball up to null sets.

To undo the truncation, write $F\subset E$ for the retained set before the last normalization, with $V(E)=1$ and $V(F)=1-b$, $b=o(D_k(E))$. Monotonicity gives
\[
 \|m_F^{-n}-m_E^{-n}\|_1
 \le (1-b)^{-k}-1+D_k(E)=O(D_k(E)).
\]
Hence $\|\sqrt{X_F}-\sqrt{X_E}\|_2^2\le\|X_F-X_E\|_1=O(D_k(E))$. Dilating the comparison ellipsoid from the volume of $F$ to that of $E$ leaves its density $X_Q$ unchanged and costs $\kappa_n b$ in volume. This contradicts divergence of the ratio. Finally $\|\sqrt{X_E}-\sqrt{\widetilde X_E}\|_2^2\le\widetilde D_k(E)-D_k(E)$ by pointwise ordering, and the two densities agree on ellipsoids.
\end{proof}

\section{Optimal small-deficit coefficients}

Write
\[
 L_{12}(a)=\dist_{L^1(\sigma)}(a,\HH_1\oplus\HH_2),\qquad
 L_{012}(a)=\dist_{L^1(\sigma)}(a,\HH_0\oplus\HH_1\oplus\HH_2).
\]
The first distance allows infinitesimal translations and volume-preserving linear maps. The second allows changes of volume as well.

\begin{theorem}\label{thm:profile}
For all $1\le k<n$,
\begin{equation}\label{profile}
 \lim_{\eta\downarrow0}\ \sup_{0<D_k(E)\le\eta}
 \frac{\alpha(E)}{\sqrt{D_k(E)}}=
 \sqrt{\frac nk}\ \max_{0\ne a\in\mathcal X}\frac{L_{12}(a)}{\sqrt{\Q_k(a)}} .
\end{equation}
The value is positive and finite. It is unchanged by using ordinary projections, or by restricting the sets to smooth bodies of positive curvature. The lower bound \eqref{sharp-comparison} is sharp.
\end{theorem}

\begin{lemma}\label{ell-distance}
Suppose $V(E_i)=1$ and \eqref{signed-layer} holds at some scale $\eps\to0$ with limit $a$. Then
\[
 \frac{\alpha(E_i)}{\eps}\longrightarrow nL_{12}(a).
\]
Dropping the equal-volume requirement on the ellipsoids gives the limit $nL_{012}(a)$.
\end{lemma}
\begin{proof}
An ellipsoid $Q_\eps=\eps b+\exp(\eps S)B$ with $S=S^{\mathsf T}$ has log radial function
\[
 \eps(b\cdot u+u^{\mathsf T}Su)+O(\eps^2)
\]
uniformly for bounded $b,S$, by solving $|\exp(-\eps S)(ru-\eps b)|^2=1$. Equal volume corresponds to $\tr S=0$. These first variations run through the indicated harmonic spaces. Subtract the signed layers in \eqref{signed-layer} for the set and this ellipsoid. Their $L^1$ difference is $|E_i\triangle Q_\eps|/(n\kappa_n\eps)$, giving the upper bound.

For the reverse bound it suffices to consider ellipsoids $Q=z+TB$, $T$ positive definite, with $|Q\triangle B|=O(\eps)$, since the ball already gives an error $O(\eps)$. The intersection with the unit ball has volume at least $\kappa_n/2$ for large indices and at most $2\kappa_{n-1}$ times the shortest semiaxis. This bounds all axes above and below as $\det T=1+O(\eps)$, and the centers are bounded. Comparing first and second moments on a common bounded ball gives $z=O(\eps)$ and $T^2-I=O(\eps)$, by the covariance formula $T^2/(n+2)$ for a uniform point in $Q$. Thus $b=z/\eps$ and $S=(\log T)/\eps$ stay bounded. Take convergent subsequences and apply the same first variation.
\end{proof}

\begin{proposition}\label{recovery}
Let $a\in\mathcal X$ be smooth and nonzero. For small $\tau>0$ take the radial graph with radius $R_\tau(u)=c_\tau e^{\tau a(u)}$, where $\int R_\tau^n=1$, and let $K_\tau$ be its solid interior. Then
\begin{equation}\label{smooth-exp}
 M(K_\tau)=\tau^2\Q_0(a)+o(\tau^2),\qquad
 D_k(K_\tau)=nk\tau^2\Q_k(a)+o(\tau^2).
\end{equation}
These expansions also hold if $\log R_\tau=\tau a+O(\tau^2)$ in $C^2$ and the volume is fixed.
\end{proposition}
\begin{proof}
The bodies have positive curvature and are strictly convex for small $\tau$, by $C^2$ closeness to the ball. Write $l=\log R_\tau$. For $u\in H$ the log radial function of the projection is
\[
 l_H(u)=\max_{z\in H^\perp}
 \left[l\left(\frac{u+z}{\sqrt{1+|z|^2}}\right)-\frac12\log(1+|z|^2)\right].
\]
Indeed these are exactly the directions projecting to the positive ray of $u$. A maximizer tends uniformly to zero by $\|l\|_\infty=O(\tau)$, and the stationarity equation then gives $z=O(\tau)$. Taylor expansion on that range gives
\[
 l_H(u)=l(u)+\frac{\tau^2}{2}|P_{H^\perp}\nabla a(u)|^2+O(\tau^3)
\]
by maximizing the linear term $\tau\nabla a\cdot z$ minus $|z|^2/2$. Volume normalization gives $\int l=-n\tau^2\|a\|_2^2/2+O(\tau^3)$. Now $m_{K_\tau}(H)=\int e^{k l_H}d\sigma_H$, so averaging the second-order expansion and using $\E[|P_{H^\perp}\nabla a|^2\mid u]=p|\nabla a|^2/(n-1)$ gives the first formula in \eqref{smooth-exp}. Since $m_{K_\tau}=1+k\tau R_ka+O(\tau^2)$ uniformly, the second follows by expanding its negative power.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:profile} and optimality in Theorem~\ref{thm:affine}]
The maximum exists by \eqref{gap}, weak compactness of the $\Q_k$ unit ball in $\mathcal X$ and compact embedding into $L^1$. It is positive by any nonzero harmonic of degree three. Smooth functions suffice by approximation and removal of the first three harmonic degrees.

For the upper bound normalize a sequence of vanishing positive deficits by Proposition~\ref{compactness} and Lemma~\ref{trim}. A zero deficit after truncation gives a vanishing original ratio by that lemma. Otherwise, along the subsequence used in \eqref{affine-expansion}, the limiting denominator squared divided by $nk\eps^2$ is
\[
 1-\tfrac12(n+1)k\|R_k A\|_2^2
 \ge \Q_k(A)
\]
by Proposition~\ref{second}, and is at least $1-\theta_{n,k}$. Lemma~\ref{ell-distance} bounds the ratio by the right side of \eqref{profile}, giving zero when $A=0$. Truncation increases the deficit by at most $o(D_k)$ and changes $\alpha$ by $o(D_k)$, so the same bound holds before normalization. It holds also with $\widetilde D_k$, by \eqref{known}.

Conversely, the bodies of Proposition~\ref{recovery} satisfy \eqref{signed-layer} at scale $\tau$ with limit $a$ by their uniform radial expansion. Thus Lemma~\ref{ell-distance} and \eqref{smooth-exp} give the matching lower bound, including for ordinary projections. In degree four the bodies are centered by symmetry and the covariance correction is $I+O(\tau^2)$ by harmonic orthogonality. Its action preserves the first-order log radial expansion in $C^2$, so the ratio in \eqref{sharp-comparison} tends to $1-\theta_{n,k}$ by \eqref{gap} and \eqref{smooth-exp}.
\end{proof}

\section{The transition from balls to ellipsoids in projection power means}

For a finite real exponent $s$, let $P_s(m)=(\int m^s)^{1/s}$ for $s\ne0$ and $P_0(m)=\exp\int\log m$. The value $+\infty$ is allowed. Milman and Yehudayoff \cite{MY} considered these means for convex bodies. For $s>-n$ the comparison with the ball follows from \eqref{known} and monotonicity in $s$. At $s=-n$ every ellipsoid is extremal, so a stability bound relative to balls must deteriorate at this endpoint.

Keep $k$ fixed and define
\[
 D_{k,s}(E)=1-\left(\frac{V(E)^{k/n}}{P_s(m_E)}\right)^n,\qquad
 \alpha_B(E)=\inf_z\frac{|E\triangle(z+V(E)^{1/n} B)|}{|E|}.
\]
Then $D_{k,-n}=D_k$. Let $C(s)$ be the least constant for $\alpha_B\le C(s)\sqrt{D_{k,s}}$ on Borel sets. For a probability density $g$ on $G(n,k)$ write $\operatorname{Ent}(g)=\int g\log g\,dH$.

\begin{theorem}\label{thm:transition}
For $s>-n$ the constant $C(s)$ is finite. Its leading divergence is
\begin{equation}\label{critical}
 \lim_{s\downarrow-n}\sqrt{s+n}\ C(s)=
 \sqrt n\sup_{\substack{Q=TB,\ T=T^{\mathsf T}>0\\ \det T=1,\ T\ne I}}
 \frac{\alpha_B(Q)}{\sqrt{\operatorname{Ent}(X_Q)}}\in(0,\infty).
\end{equation}
The limit is the same for ordinary projections and for the restriction to ellipsoids. The power $1/2$ on the deficit is sharp for every fixed finite $s>-n$.
\end{theorem}
\begin{proof}
We first record two facts about volume-normalized ellipsoids. Write $Q=TB$ as in \eqref{critical}, allowing $T=I$. Translations do not affect the following arguments. We have
\[
 m_Q(H)=|\det(T|_H)|,\qquad \int X_Q=1 .
\]
If $T$ escapes compact sets, rotate its axes to a fixed ordered basis. The product of the $k$ largest eigenvalues tends to infinity, since it is at least $\|T\|_{\rm op}^{(n-k)/(n-1)}$ by ordering the logarithms. The projection volume factor is at least this product times the absolute projection determinant of $H$ onto the first $k$ coordinates. The latter is positive a.e., so $X_Q\to0$ in measure.

For $T=\exp S$ near $I$, $S$ symmetric traceless,
\[
 \sqrt{X_Q(H)}=1-\tfrac n2\tr(P_H S)+O(\|S\|^2)
\]
uniformly in $H$. The linear map is injective, as seen by taking $H$ spanned by any $k$ eigenvectors of $S$. Moreover $\alpha_B(Q)\asymp\|S\|$ near zero. The upper bound follows by radial comparison, and the lower bound by comparing centered second moments against a translated ball with small symmetric difference, as in Lemma~\ref{ell-distance}. Thus
\begin{equation}\label{ell-control}
 \alpha_B(Q)\le C\|\sqrt{X_Q}-1\|_2,\qquad
 \|X_Q-1\|_\infty\le C_{\mathcal K}\alpha_B(Q)\quad(T\in\mathcal K)
\end{equation}
for each compact set $\mathcal K$ of the allowed matrices. Indeed $X_Q=1$ a.e. forces all products of $k$ eigenvalues to be one, hence $T=I$, and the escape case was just excluded from a neighborhood of the uniform density. Since $x\log x-x+1\ge(\sqrt x-1)^2$, the supremum in \eqref{critical} is finite and is positive by any nonball ellipsoid.

Normalize $V(E)=1$ and set $r=-s/n$, initially $1/2\le r<1$. Write $X=X_E$ and $d=D_{k,s}(E)=1-(\int X^r)^{1/r}$. Then $D_k\le d$. Define the nonnegative convex function
\[
 F_r(x)=\frac{rx+1-r-x^r}{1-r}\qquad(x\ge0).
\]
Weighted arithmetic-geometric mean gives $x^r\le(2r-1)x+2(1-r)\sqrt x$. Consequently
\begin{equation}\label{powergap}
 d\ge1-\int X^r=rD_k+(1-r)\int F_r(X),\qquad
 F_r(x)\ge(\sqrt x-1)^2 .
\end{equation}
Take the ellipsoid in \eqref{joint}. The triangle inequality, \eqref{ell-control} and \eqref{powergap} imply
\[
 \alpha_B(E)\le C\sqrt d+\alpha_B(Q)
 \le C'\sqrt{d/(1-r)}.
\]
For the remaining exponents use monotonicity of the power means.

For a fixed nonspherical ellipsoid, differentiation at $r=1$ gives
\[
 D_{k,-nr}(Q)=(1-r)\operatorname{Ent}(X_Q)+o(1-r).
\]
This proves the lower bound in \eqref{critical}. For the reverse bound it suffices to consider sequences $r\uparrow1$ with $b=\alpha_B(E)>0$ and $d\le C(1-r)b^2$, since the lower bound is positive. With $g=X_Q$ from \eqref{joint},
\begin{equation}\label{ell-close}
 |\alpha_B(Q)-b|+\|X-g\|_1\le C\sqrt{1-r}\,b .
\end{equation}
The density estimate follows by Cauchy--Schwarz. These ellipsoids stay in a compact range of shapes. Otherwise $g\to0$ in measure along a subsequence, so $X\to0$ in measure while $\int X\to1$. For any fixed $L>1$, convexity gives $F_r(X)\ge F_r'(L)(X-L)_+$. The integral of $(X-L)_+$ then tends to one and $F_r'(L)\to\log L$, contradicting the bounded integrals in \eqref{powergap} as $L\to\infty$.

On the resulting common compact subinterval of $(0,\infty)$ containing the values of $g$ and one, $F_r''(x)=r x^{r-2}=1/x+O(1-r)$. The function and its derivative vanish at one. By \eqref{ell-control} and \eqref{ell-close},
\[
 \int F_r(g)=\operatorname{Ent}(g)+O((1-r)b^2),\qquad
 \|F_r'(g)\|_\infty=O(b).
\]
The tangent inequality at $g$ now gives
\[
 \frac{d}{1-r}\ge\int F_r(X)\ge
 \int F_r(g)+\int F_r'(g)(X-g)\ge\operatorname{Ent}(g)-o(b^2).
\]
Since $\operatorname{Ent}(g)\ge c\alpha_B(Q)^2$ and $\alpha_B(Q)/b\to1$, this is the upper bound in \eqref{critical}. Ordinary projections give a larger deficit and have the same ellipsoid examples.

Finally, at any fixed $s>-n$ take $T=\exp(\tau S)$ with $S\ne0$ symmetric traceless. The first variation of the power mean is zero by rotational averaging, so $D_{k,s}(TB)=O_s(\tau^2)$, whereas $\alpha_B(TB)\asymp|\tau|$. This proves sharpness.
\end{proof}

\subsection{The small-deficit constant at fixed power}

Define the local counterpart of $C(s)$ by
\[
 C_{\rm loc}(s)=\lim_{\eta\downarrow0}
 \sup_{0<D_{k,s}(E)\le\eta}\frac{\alpha_B(E)}{\sqrt{D_{k,s}(E)}} .
\]
Set $\mathcal Y=H^1(\sph^{n-1})\cap(\HH_0\oplus\HH_1)^\perp$, with orthogonality in $L^2$. For $a\in\mathcal Y$ put
\[
 \Q_{k,s}(a)=\Q_0(a)+\frac{(s-1)k}{2}\|R_ka\|_2^2,\qquad
 L_1(a)=\dist_{L^1(\sigma)}(a,\HH_1).
\]

\begin{proposition}\label{power-local}
For every finite $s>-n$,
\begin{equation}\label{power-local-formula}
 C_{\rm loc}(s)=\sqrt{\frac nk}
 \max_{0\ne a\in\mathcal Y}\frac{L_1(a)}{\sqrt{\Q_{k,s}(a)}} .
\end{equation}
In particular, putting $R_n=\max_{0\ne a\in\HH_2}\|a\|_1/\|a\|_2$, we have
\begin{equation}\label{power-local-critical}
 C_{\rm loc}(s)^2=
 \frac{2n(n-1)R_n^2}{kp(s+n)}+O_{n,k}(1)\qquad(s\downarrow-n).
\end{equation}
Both formulas also hold for ordinary projections.
\end{proposition}
\begin{proof}
For fixed $s$, Theorem~\ref{thm:transition} gives convergence to $B$ in measure after translation at $V=1$. As $D_k\le D_{k,s}$, the truncation in Lemma~\ref{trim} discards $o(D_{k,s})$ and increases $D_{k,s}$ by at most $o(D_{k,s})$ by monotonicity in the set of the power mean. In the case $D_k=0$ the sets are ellipsoids up to null sets and their shapes tend to the ball by \eqref{ell-control} or the moment argument in Lemma~\ref{ell-distance}. No truncation is needed in this case.

Use only translation and volume normalization after truncation, omitting the covariance correction. In Sections~4--7 the only use of scalar covariance before the spectral estimate \eqref{gap} was to remove $\HH_2$ in Proposition~\ref{layers}. We therefore have $A\in\mathcal Y$ and $\Q_0(A)\le1$. Uniform convergence of $m_E$ and Proposition~\ref{first-strong} give
\[
 \frac{D_{k,s}}{nk\eps^2}=1+\frac{(s-1)k}{2}\|R_kA\|_2^2+o(1)
\]
by Taylor expansion of the power mean, using $\log m_E$ at $s=0$. The right side without the error is at least $\Q_{k,s}(A)$. For $s<1$, the largest eigenvalue on the mean-zero subspace in Lemma~\ref{spectrum} is $\lambda_1=p/(k(n-1))$, and $\Q_0$ has smallest coefficient $p(n+1)/(2(n-1))$ on $\mathcal Y$. Hence the limiting expression is at least $\min(1,(s+n)/(n+1))$ for all $s>-n$.

The argument of Theorem~\ref{thm:profile} now gives \eqref{power-local-formula}, allowing translations alone in Lemma~\ref{ell-distance}. For recovery, the proof of Proposition~\ref{recovery} requires only zero mean, and expanding the power mean gives $\Q_{k,s}$ in place of $\Q_k$.

Write $a=a_2+h$ with $a_2\in\HH_2$ and $h\in\mathcal X$. Then
\[
 \Q_{k,s}(a)=\frac{p(s+n)}{2(n-1)}\|a_2\|_2^2+\Q_{k,s}(h),
 \qquad \Q_{k,s}(h)\ge\Q_k(h).
\]
Evenness gives $L_1(a_2)=\|a_2\|_1$ by pairing antipodal points. The lower bound in \eqref{power-local-critical} follows by taking $h=0$. Conversely $L_1(a)\le R_n\|a_2\|_2+C\sqrt{\Q_k(h)}$ by \eqref{gap}. Cauchy--Schwarz with the two displayed energy terms gives the upper bound.
\end{proof}

\subsection{The extremal quadratic harmonic}

\begin{lemma}\label{quadratic}
For $h(x)=x^{(x-1)/2}/\Gamma(x/2)$, $d=\lfloor n/2\rfloor$ and $e=\lceil n/2\rceil$,
\[
 R_n=4\sqrt{\frac{n+2}{2n}}\frac{h(d)h(e)}{h(n)} .
\]
The maximizing traceless symmetric matrices have exactly two eigenvalues, with multiplicities $d$ and $e$.
\end{lemma}
\begin{proof}
Diagonalize and normalize the eigenvalues by $\sum_i\lambda_i=0$ and $\sum_i\lambda_i^2=1$. The spherical second moment of $\sum_i\lambda_i u_i^2$ is then $2/(n(n+2))$. At a maximizer discard its zero eigenvalues, leaving $m\ge2$ entries. On the unit sphere in $\R^m$ write $q(u)=\sum_{i\le m}\lambda_i u_i^2$ and $F=\int |q|\,d\sigma_m$. Conditioning on the length of the first $m$ coordinates shows that the original first absolute moment is $mF/n$.

On the smaller sphere zero is a regular value of $q$, since every remaining eigenvalue is nonzero. Variation of the nonzero eigenvalues under the two constraints gives
\[
 \int u_i^2\operatorname{sgn}(q)\,d\sigma_m=F\lambda_i+c .
\]
The coefficient $F$ follows by contracting with $\lambda$. Apply the infinitesimal rotation $u_j\partial_i-u_i\partial_j$ to $u_i u_j\operatorname{sgn}(q)$ and integrate. For $\lambda_i\ne\lambda_j$ the two identities yield
\[
 \int u_i^2u_j^2\,\delta_0(q)\,d\sigma_m=F/4 .
\]
Here the level measure is surface measure on $q=0$ divided by the sphere area and by $|\nabla q|$. The computation follows by smoothing the sign function and using coarea at the regular level.

Group equal eigenvalues as $\beta_l$ of multiplicities $m_l$, and let $X_l$ be the sum of the corresponding coordinate squares. With $d\mu=\delta_0(q)d\sigma_m$,
\[
 \int X_l X_j\,d\mu=\tfrac14 Fm_lm_j\qquad(l\ne j).
\]
The same formula holds on the diagonal by $\sum_j\beta_j X_j=0$ on the level, $\sum_j\beta_jm_j=0$ and $\beta_l\ne0$. Thus all $X_l/m_l$ agree on the level, first a.e. and then everywhere by continuity. The possible $X_l$ include every point of the positive simplex cut out by $\sum X_l=1$ and $\sum\beta_l X_l=0$, since one may choose the group lengths freely. This slice contains the interior point $X_l=m_l/m$ and has positive dimension if there are at least three groups. Exactly two groups remain.

Let their sizes be $a,b$ with $m=a+b$. Up to sign $q=(mX-a)/\sqrt{abm}$ with $X$ of beta law $(a/2,b/2)$. Integration at its mean gives
\[
 \E|X-a/m|=\frac{4(a/m)^{a/2}(b/m)^{b/2}}{m\,{\rm B}(a/2,b/2)},
 \qquad mF=4\frac{h(a)h(b)}{h(a+b)} .
\]
For the first equality integrate the derivative of $x^{a/2}(1-x)^{b/2}$ on $[a/m,1]$ and use the zero mean of $X-a/m$.
Finally $\log h$ is strictly concave. Indeed,
\[
 (\log h)''(x)=\frac1{2x}+\frac1{2x^2}
   -\frac14\sum_{j=0}^\infty(x/2+j)^{-2}<0
\]
by the strict trapezoid bound for $(x/2+t)^{-2}$ on the positive half-line. Consequently $h(a)h(b)/h(a+b)$ increases strictly in either argument, and at fixed sum is largest when the two integers are as close as possible. This excludes zero eigenvalues and proves the formula.
\end{proof}

\subsection{Strict separation of the two coefficients in odd dimensions}

\begin{theorem}\label{strict}
For every odd $n\ge3$ and every $1\le k<n$,
\[
 \lim_{s\downarrow-n}\sqrt{s+n}\ C(s)
 >
 \lim_{s\downarrow-n}\sqrt{s+n}\ C_{\rm loc}(s)
 =\sqrt{\frac{2n(n-1)}{kp}}\,R_n .
\]
In these dimensions the supremum in \eqref{critical} is attained by a nonspherical ellipsoid.
\end{theorem}
\begin{proof}
Write $Q_t=e^{tS}B$ with $S$ real symmetric and traceless. The best ball center is zero. Indeed the average of the intersections $Q_t\cap(B+z)$ and $Q_t\cap(B-z)$ in the sense of Minkowski addition lies in $Q_t\cap B$, and the two intersections have equal volume. Apply Brunn--Minkowski. For $a(u)=u^{\mathsf T}Su$ this gives
\begin{equation}\label{even-distance}
 \alpha_B(Q_t)=\int\big||e^{-tS}u|^{-n}-1\big|\,d\sigma
             =n|t|\|a\|_1+o(t^2).
\end{equation}
To see the second-order cancellation, divide the expression inside the absolute value by $t$. Its $L^1$ norm is differentiable at zero since $a$ has a null zero set for $S\ne0$. This norm is even, as the determinant-one change $e^{-tS}$ exchanges the two bodies with the pair $B,Q_{-t}$. The derivative therefore vanishes.

By \eqref{covariance} the entropy is $n\int\log|\det(e^{-tS}|_H)|\,dH$. Its expansion is
\begin{align}
 \operatorname{Ent}(X_{Q_t})
 &=\frac{nkp}{(n-1)(n+2)}\,t^2\tr S^2 \label{cubic}\\
 &\quad-\frac{2n^2kp(p-k)}{3(n-1)(n-2)(n+2)(n+4)}\,t^3\tr S^3
 +O_S(t^4).\notag
\end{align}
Indeed the integrated Taylor coefficients are symmetric polynomials of the eigenvalues. In degrees one, two and three the trace constraint leaves only zero, a multiple of $\tr S^2$ and a multiple of $\tr S^3$, respectively. For $S=vv^{\mathsf T}-I/n$ with $|v|=1$, the integrand before multiplying by $n$ is
\[
 kt/n+\tfrac12\log\big(1+(e^{-2t}-1)Y\big),\qquad
 Y=|P_Hv|^2\sim{\rm Beta}(k/2,p/2).
\]
Its quadratic and cubic coefficients are $Y(1-Y)$ and $-2Y(1-Y)(1-2Y)/3$. The beta moments give \eqref{cubic}.

The quadratic term and $\|a\|_2^2=2\tr S^2/(n(n+2))$ show that the largest limiting value of $\sqrt n\,\alpha_B(Q_t)/\sqrt{\operatorname{Ent}(X_{Q_t})}$ at the ball is precisely the local coefficient in the theorem. The first-order expansions are uniform on $\tr S^2=1$. Choose a maximizing $S$ in Lemma~\ref{quadratic}. In odd dimension the two multiplicities differ, so $\tr S^3\ne0$, and also $p-k\ne0$. Choose the sign of $t$ to make the cubic term negative. By \eqref{even-distance} the numerator has no term of order $t^2$, so the quotient strictly exceeds its limit for sufficiently small such $t$.

An escaping sequence of ellipsoids has $X_Q\to0$ in measure and $\int X_Q=1$. Its entropy diverges by the tangent bound $x\log x-x+1\ge(\log L)(x-L)_+$ for $L>1$, as in the proof of Theorem~\ref{thm:transition}. The ratio then tends to zero. Compactness away from the ball and continuity now imply attainment.
\end{proof}

\paragraph{The plane.}
When $n=2$ the global and local coefficients both equal $4\sqrt2/\pi$. To see this, write $T=\operatorname{diag}(e^t,e^{-t})$, $t>0$. The squared radial function of $Q=TB$ is $(\cosh(2t)-\sinh(2t)\cos(2\varphi))^{-1}$. It crosses one at $\varphi=\arctan(e^{-t})$ in the first quadrant. Its antiderivative there is $\arctan(e^{2t}\tan\varphi)$. Thus
\[
 \alpha_B(Q)=\frac4\pi\arcsin(\tanh t),\qquad
 \operatorname{Ent}(X_Q)=2\log\cosh t .
\]
For the entropy, average the logarithm of the modulus of $\cosh t\,e^{i\varphi}-\sinh t\,e^{-i\varphi}$ and multiply by two. The logarithm of the remaining factor $|1-\tanh t\, e^{-2i\varphi}|$ has mean zero by its power series. With $x=\arcsin(\tanh t)$ the entropy is $-2\log\cos x>x^2$ and is asymptotic to $x^2$ at zero. This proves the planar claim by \eqref{critical}.

\subsection{Separation in large even dimensions}

\begin{proposition}\label{strict-even}
Fix $\eta>0$. For all sufficiently large even $n$ and all $k$ satisfying
\[
 |1-2k/n|\ge 1/\sqrt{2}+\eta,
\]
the strict inequality and attainment in Theorem~\ref{strict} hold.
In particular this applies for fixed projection dimension or fixed codimension as $n\to\infty$.
\end{proposition}
\begin{proof}
Write $a=n/2-1$, $b=n/2+1$, $q=a/n$, $w=q(1-q)$,
$d=(p-k)/n$ and $S=P-qI$, where $P$ is an orthogonal projection of rank $a$.
Use $Q_t=e^{tS}B$ with $t=c/n^2$ and $c$ bounded above and away from zero in absolute value.
We compare its quotient in \eqref{critical} with the local limit in \eqref{power-local-critical}.

First, at $t=0$ the limiting quotient in this direction, divided by the optimal local limit, is
\[
 \frac{h(a)h(b)}{h(n/2)^2}=1-\frac{8}{3n^3}+O(n^{-4})
\]
by Lemma~\ref{quadratic}. Indeed $(\log h)''(x)=-1/(3x^3)+O(x^{-4})$
by Euler--Maclaurin applied to the series in that proof.

Next $\tr S^3/\tr S^2=2/n$. The entropy in \eqref{cubic} divided by its quadratic term equals
\[
 1-\frac{4(p-k)t}{3(n-2)(n+4)}+O(t^2).
\]
The error is uniform in $k$. The fourth derivative of
$\frac12\log\det(P_H e^{-2tS}|_H)$ is $O(k)$ for small $t$,
since $\|S\|_{\rm op}\le1$ and the compressed matrix and its inverse have bounded norms.
By the complementary minor identity the same logarithm is
$\frac12\log\det(P_{H^\perp}e^{2tS}|_{H^\perp})$, giving also $O(p)$.
The quadratic coefficient before multiplication by $n$ is comparable to $\min(k,p)$.

Finally, let $f$ be the beta density with parameters $a/2,b/2$ and put
$z(t)=(1-e^{-2qt})/(1-e^{-2t})$. The radial formula yields
\[
 \alpha_B(Q_t)=2\left|\int_{z(-t)}^{z(t)}f(y)\,dy\right|.
\]
Indeed $y=|Pu|^2$ has density $f$, and for $t>0$ the radial function exceeds
one when $y>z(t)$. Its $n$th power is the density of the image direction
$e^{tS}u/|e^{tS}u|$, which has squared projected length
$e^{2t}y/(1+(e^{2t}-1)y)$. The preimage of the same cap is $y>z(-t)$.
Evenness handles $t<0$.

Here $z(\pm t)=q\pm wt+O(t^2)$ and $z(t)-z(-t)=2wt+O(t^3)$ uniformly.
At $q$ the first two derivatives of $\log f$ are $O(1/n)$ and
$-n/(2w)+O(1)$, and the third is $O(n)$ on a fixed neighborhood of $1/2$.
Taylor expansion and averaging $(y-q)^2$ on this interval thus give
\[
 \frac{\alpha_B(Q_t)}{4w f(q)|t|}
 =1-\frac{nw t^2}{12}+O(n^{-4})
 =1-\frac{c^2}{48n^3}+O(n^{-4}).
\]
Combining the three expansions gives
\[
 \frac{\sqrt n\,\alpha_B(Q_t)/\sqrt{\operatorname{Ent}(X_{Q_t})}}
      {\sqrt{2n(n-1)/(kp)}\,R_n}
 =1+\frac1{n^3}\left(-\frac83+\frac{2dc}{3}-\frac{c^2}{48}\right)
 +O(n^{-4}).
\]
For $c=16d$ the coefficient is $8(2d^2-1)/3$, uniformly positive in the stated range.
The same compactness argument as in Theorem~\ref{strict} yields attainment.
\end{proof}

\subsection{Strict separation for lines and hyperplanes in every dimension above two}

\begin{proposition}\label{strict-endpoint}
For $n\ge3$ and $k=1$ or $n-1$, the strict inequality and attainment in Theorem~\ref{strict} hold.
\end{proposition}
\begin{proof}
It remains to treat even $n=2m\ge4$ and $k=1$.
Indeed the complementary minor identity identifies the entropy for hyperplanes at $T$ with that for lines at $T^{-1}$, and $\alpha_B$ is unchanged by this inversion.

Use the two multiplicities $a=m-1$, $b=m+1$ as above, with $q=a/n$,
$w=q(1-q)$, $S=P-qI$ and $\operatorname{rank}P=a$.
Write $F(t)=\operatorname{Ent}(X_{Q_t})/n$ and
\[
 A(t)=\frac{\alpha_B(Q_t)}{4wf(q)t},\qquad
 B(t)=\frac{F(t)}{F''(0)t^2/2}\qquad(t>0),
\]
where $f$ is the beta density with parameters $a/2,b/2$.
The quotient in \eqref{critical} divided by its optimal local limit is
\[
 \frac{h(m-1)h(m+1)}{h(m)^2}\,\frac{A(t)}{\sqrt{B(t)}} .
\]
We give lower bounds on the logarithm of this expression.

For $L(x)=\log(\sinh(x)/x)$ we have $L'(x)\le x/3$ for $x>0$,
as follows by differentiating $(1+x^2/3)\sinh x-x\cosh x$.
Equivalently $(1-e^{-u})^{-1}\le1/u+1/2+u/12$.
Integrating the latter inequality against $u e^{-xu/2}$ bounds the series
in Lemma~\ref{quadratic} and gives $(\log h)''(x)\ge-1/(3x^3)$.
Integration with the triangular weight on $[m-1,m+1]$ shows that
\[
 \log\frac{h(m-1)h(m+1)}{h(m)^2}\ge-\frac1{3m(m^2-1)} .
\]

Next, differentiate the beta integral between $z(-t)$ and $z(t)$ above.
The functions $f(z(\pm t))z(\pm t)(1-z(\pm t))$ agree,
since $z(\pm t)=e^{\pm(1-q)t}\sinh(qt)/\sinh t$ and
$1-z(\pm t)=e^{\mp qt}\sinh((1-q)t)/\sinh t$.
The two endpoint log odds differ by $2t$. Consequently
\[
 \frac{(d/dt)\alpha_B(Q_t)}{4wf(q)}
 =\exp\!\left(m[qL(qt)+(1-q)L((1-q)t)-L(t)]\right)
 \ge e^{-mwt^2/2},
\]
where the inequality follows by integrating $L'(x)\le x/3$.
Averaging from zero to $t$ and using Jensen gives $\log A(t)\ge-mwt^2/6$.

For the entropy, let $Z$ have density $f$. Then
\[
 F(x)=qx+\tfrac12\E\log\left(1+(e^{-2x}-1)Z\right).
\]
Twice differentiating weights the law of $Z$ by $Z(1-Z)$ at zero.
After the substitution $v=1-2Z$, the resulting probability density is proportional to
$(1+v)(1-v^2)^{(m-1)/2}$ on $[-1,1]$.
Thus with $y=\tanh x$,
\[
 \frac{F''(x)}{F''(0)}=(1-y^2)\E_0\frac{1+v}{(1+yv)^2},
\]
where $\E_0$ denotes the symmetric density proportional to $(1-v^2)^{(m-1)/2}$.
With $M_j=\E_0 v^{2j}=(1/2)_j/((m+2)/2)_j$ the power series is
\[
 1-\frac{2y}{m+2}
 +\sum_{j\ge1} M_j y^{2j}
 \left(-(m-1)+\frac{2j(m-1)-2}{m+2j+2}y\right).
\]
Every summand is nonpositive for $0\le y<1$. Keep only $j=1$.
For $m\ge3$, $0\le x\le4/9$, using $x-x^3/3\le y\le x$ gives
\[
 \frac{F''(x)}{F''(0)}
 \le 1+\frac{-2x-(m-1)x^2+(m-1)x^3/2+2(m-1)x^4/3}{m+2}.
\]
Here $2/3+2(m-2)/(m+4)\le(m-1)/2$.

Take $t=4/m^2$. Integrating the last bound at $x=rt$ against $2(1-r)\,dr$ on $[0,1]$ yields
\[
 B(t)\le1-v_m,\qquad
 v_m=\frac{2t/3+2(m-1)t^2/15}{m+2},
\]
since $1/6-t/20-2t^2/45\ge2/15$.
It follows that the logarithm of the desired ratio is at least
\[
 \frac{v_m}{2}+\frac{v_m^2}{4}
 -\frac1{3m(m^2-1)}-\frac{mwt^2}{6}>0 .
\]
For $m\ge6$ the sum of the two subtracted terms is less than $1/m^3$,
while $v_m/2\ge4/(3m^2(m+2))\ge1/m^3$.
For $m=3,4,5$ direct substitution gives a lower bound greater than $1/4000$ in all three cases.

Finally let $m=2$ and $t=\log3$.
The beta parameters are $1/2,3/2$ and
$z(-t)=(\sqrt3-1)/8$, $z(t)=(9-3\sqrt3)/8$.
With $D=\sqrt{10\sqrt3-12}/8$, integration by $Z=\sin^2\varphi$ yields
\[
 \alpha_B(Q_t)=\frac4\pi\left[
 \arctan\frac{2D}{1+2z(-t)}+(\sqrt3-1)D\right]>0.846 .
\]
For the entropy use $Z=\cos^2\varphi$, giving weight $2(1-\cos2\varphi)/\pi$
on $[0,\pi/2]$. Expanding the logarithm of
$|(2/3)(1-e^{2i\varphi}/2)|$ in the formula for $F$ gives
\[
 \operatorname{Ent}(X_{Q_t})=1+\log(16/27)<0.477.
\]
The first numerical bound follows from $1.73205<\sqrt3<1.73206$,
$\pi<3.1416$ and the alternating arctangent sum through degree eleven at $0.48743$.
The second follows from the first three terms of $2\operatorname{arctanh}(11/43)$.
Since $0.846^2>3(0.477)/2$, the global test exceeds the local limit $\sqrt6$.
Attainment follows as in Theorem~\ref{strict}.
\end{proof}

\subsection{The maximizing ellipsoid for line projections in dimension three}

The entropy problem can be solved further for lines. We first restrict the axis lengths at a maximum in arbitrary dimension.

\begin{lemma}\label{shortaxes}
Let $k=1$ and $n\ge3$. At a maximizing ellipsoid $Q=TB$ in \eqref{critical}, no semiaxis has length one. At least two semiaxes have length below one, and all such semiaxes have the same length.
\end{lemma}
\begin{proof}
Write $A=\alpha_B(TB)$ and $E=\operatorname{Ent}(X_{TB})$. In an eigenbasis of $T$ let its eigenvalues be $e^{\ell_i}$, set $x_i=e^{2\ell_i}$ and put $q(u)=\sum_i(x_i-1)u_i^2$. For a variation $v$ of $\ell$ with $\sum_i v_i=0$, we have
\[
 dA(v)=n\sum_i v_i\E[\operatorname{sgn}(q)u_i^2],\qquad
 dE(v)=-n\sum_i v_i B_i,\qquad
 B_i=\E\frac{u_i^2/x_i}{\sum_j u_j^2/x_j}.
\]
To compute $dA$, first differentiate \eqref{even-distance} under the integral. The zero set of $q$ is null, so dominated convergence applies. Now use the change of direction $u\mapsto Tu/|Tu|$. Its Jacobian cancels the radial power. The formula for $dE$ follows from $E=(n/2)\E\log(\sum u_j^2/x_j)$. In $B_i$ we can replace the coordinates of $u$ by independent standard normals. The Laplace integral of a reciprocal then yields
\[
 w(t)=\prod_j(1+t/x_j)^{-1/2},\qquad
 B_i=\frac12\int_0^\infty\frac{w(t)}{x_i+t}\,dt .
\]
For this fixed $w$ let
\[
 D(x,y)=\int_0^\infty\frac{w(t)}{(x+t)(y+t)}\,dt.
\]
Stationarity of $A/\sqrt E$ in direction $e_i-e_j$ gives
\[
 \E[\operatorname{sgn}(q)(u_i^2-u_j^2)]
 =\frac{A}{4E}(x_i-x_j)D(x_i,x_j).
\]
Smooth the sign by convolution with a smooth compactly supported probability kernel $\delta_\eps$ at scale $\eps$. Infinitesimal rotation as in Lemma~\ref{quadratic} now gives
\[
 \lim_{\eps\to0}\E[\delta_\eps(q)u_i^2u_j^2]
 =C D(x_i,x_j),\qquad C=A/(16E),\qquad x_i\ne x_j.
\]
We also have $\E[q\delta_\eps(q)u_i^2]\to0$ by dominated convergence, even if $q$ has a singular zero.

Index the distinct squared lengths by $g$, writing $m_g$ for their multiplicities, $X_g=\sum_{i\in g}u_i^2$ and $\lambda_g=x_g-1$. Put
\[
 L(z)=\frac{z-1}{\log z},\quad L(1)=1,\qquad H(x,z)=L(x)L(z)D(x,z).
\]
For $x\le1$, $H(x,z)$ is strictly decreasing in $z$. Indeed $d\nu_z=L(z)\,dt/[(1+t)(z+t)]$ has mass one. If $z'>z$, the ratio $d\nu_{z'}/d\nu_z$ is strictly increasing in $t$, whereas $w(t)(1+t)/(x+t)$ is strictly decreasing. Split its two integrals at the crossing of the densities.

Write $\pi_g=m_g|\log x_g|$. The sums of the $\pi_g$ for $x_g>1$ and $x_g<1$ agree, with common value $\Pi>0$. For a unit axis group, $\E[q\delta_\eps(q)X_g]\to0$ would give
\[
 0=\sum_{x_h>1}\pi_h H(1,x_h)-\sum_{x_h<1}\pi_h H(1,x_h)<0 .
\]
Since every $\lambda_g$ is now nonzero, the vanishing of these expectations determines the diagonal limits from the off-diagonal ones. Thus
\[
 M_{gh}=C^{-1}\lim_{\eps\to0}\E[\delta_\eps(q)X_g X_h]
\]
defines a positive semidefinite matrix with $M\lambda=0$ and $M_{gh}=m_gm_hD(x_g,x_h)$ for $g\ne h$. Test on $(\lambda_g y_g)_g$ and eliminate the diagonal. This gives
\begin{align*}
 &\sum_{\substack{g<h\\\lambda_g\lambda_h>0}}\pi_g\pi_h H(x_g,x_h)(y_g-y_h)^2\\
 &\qquad\le\sum_{\substack{g<h\\\lambda_g\lambda_h<0}}\pi_g\pi_h H(x_g,x_h)(y_g-y_h)^2 .
\end{align*}
If there were two distinct groups $i,j$ below one, take $y$ nonzero supported on them, with $\pi_i y_i+\pi_j y_j=0$. Put $c_i=H(x_i,1)$ and similarly for $j$. The contribution of $i,j$ on the left is
\[
 (\pi_i+\pi_j)H(x_i,x_j)(\pi_i y_i^2+\pi_j y_j^2)
 >(\pi_i+\pi_j)(\pi_i c_i y_i^2+\pi_j c_j y_j^2).
\]
Every other group below one adds at least its weight times the last parenthesis. Thus the left side exceeds $\Pi(\pi_i c_i y_i^2+\pi_j c_j y_j^2)$ while the right side lies below it.

Finally write $w_x=w$ and let $w_{1/x}$ denote the product with reciprocal parameters. Gaussian averaging of the integral for a difference of logarithms gives
\[
 E(T)-E(T^{-1})=\frac n2\int_0^1(1-t^{n/2})
 \big(w_{1/x}(t)-w_x(t)\big)\frac{dt}{t}.
\]
Indeed the initial integral runs from zero to infinity without the factor $1-t^{n/2}$. Its interchange with expectation is absolutely integrable because for each Gaussian input the integrand has constant sign in $t$ and the logarithm of the ratio is bounded. On the upper half use $w_x(1/t)=t^{n/2}w_{1/x}(t)$. For $0<t<1$ the function
\[
 g_t(v)=\log(1+t e^v)-\log(1+t e^{-v})
\]
is odd and strictly convex on $v>0$. Its second derivative is $h(te^v)-h(te^{-v})$ where $h(y)=y/(1+y)^2$ is strictly decreasing in $|\log y|$. If exactly one $\log x_i$ is negative and at least two are positive, strict superadditivity gives $\sum_i g_t(\log x_i)<0$. Then $w_{1/x}>w_x$ on $(0,1)$, and inversion strictly decreases the entropy at unchanged asymmetry. This is incompatible with maximality.
\end{proof}

\begin{proposition}\label{three}
In dimension three the maximizing matrix for $k=1$ in \eqref{critical} is unique up to orthogonal conjugacy and equals $\operatorname{diag}(\sqrt s,\sqrt s,1/s)$ with $s$ given below. For $k=2$ its inverse is optimal and unique up to the same symmetry.
\end{proposition}
\begin{proof}
By Lemma~\ref{shortaxes} and the complementary minor formula it suffices to optimize over the indicated matrices for $0<s<1$. Put $b=\sqrt{1-s^3}$ and $F=\operatorname{arctanh}(b)/b$. Since $|u_3|$ is uniform on $[0,1]$,
\[
 A=\frac{2(1-s)}{\sqrt{1+s+s^2}},\qquad E=3(F-1+\log s).
\]
Indeed $|T^{-1}u|^{-3}=s^{3/2}(1-b^2u_3^2)^{-3/2}$ crosses one at $u_3^2=(1+s+s^2)^{-1}$. Its primitive is $s^{3/2}u_3/\sqrt{1-b^2u_3^2}$, and $\int_0^1\log(1-b^2v^2)\,dv=3\log s-2+2F$.

Set $D=3s(2+2s+s^2)$, $N=1+2s^3+6s(1+s)(1-\log s)$ and
\[
 Y=\operatorname{arctanh}(b)-b N/D.
\]
The parameter in the assertion is the unique interior zero of $Y$. Indeed,
\[
 \left(\log(A^2/E)\right)'=-\frac{3D Y}{2s(1-s^3)b E}.
\]
Differentiating gives $Y'=(P+Q\log s)/(2s b D^2)$ with
\begin{align*}
 P&=6s(1-s)(2-9s^2-22s^3-27s^4-21s^5-10s^6-3s^7),\\
 Q&=-18s^4(4+8s+12s^2+5s^3+s^4).
\end{align*}
The derivative of $W=P/Q+\log s$ equals $324s^4(1-s)^2/Q^2$ times
\[
 8+32s+68s^2+60s^3-32s^4-148s^5-192s^6-134s^7-55s^8-11s^9-s^{10}.
\]
This polynomial is positive at zero, negative at one and has one sign change. Descartes' rule gives exactly one zero in $(0,1)$. Thus $W$ first increases and then decreases, from $-\infty$ to the limiting value zero, crossing zero exactly once in the open interval. Since $Q<0$, the same conclusion holds for $Y$, also with endpoint values $-\infty,0$. Its unique interior zero gives the maximum. Numerically $s\simeq0.590521$ and $\sqrt3 A/\sqrt E\simeq 2.148154$.
\end{proof}

\section{The affine inequality for functions of bounded variation}

The transfer to functions uses the projections of level sets. Along a line, the variation of an indicator counts two endpoints of each occupied interval. A positive-fiber projection counts the line just once, even when there are several such intervals. This gives the inequality in the direction needed to apply Theorem~\ref{thm:affine}.

\begin{theorem}\label{thm:bvprofile}
For $q=n/(n-1)$ and the normalized functional distance of Theorem~\ref{thm:bv},
\begin{equation}\label{bv-formula}
 \lim_{\eta\downarrow0}\sup_{0<\delta_a(f)\le\eta}
       \frac{d_a(f)}{\sqrt{\delta_a(f)}}
 =\frac{n}{\sqrt{n-1}}\max_{0\ne a\in\mathcal X}
       \frac{L_{012}(a)}{\sqrt{\Q_{n-1}(a)}} .
\end{equation}
The value is positive and finite and is unchanged on restricting to indicators of smooth strictly convex bodies.
\end{theorem}

\subsection{Signed layers and the directional energy}

Normalize $\|f\|_q=1$. Choose a Borel representative and put $E_t=\{f>t\}$ for $t>0$, $E_t=\{f<t\}$ for $t<0$. These sets have finite measure. Ignore all null layers. Write
\[
 z_t=|E_t|^{1/q},\qquad e_t=\operatorname{sgn}(t)\ind_{E_t}/z_t,\qquad
 a_f(u)=\frac{|D_u f|(\R^n)}{2\kappa_{n-1}} .
\]
For $m_t(u)=m_{E_t}(u^\perp)$,
\begin{equation}\label{line-variation}
 a_f(u)\ge\int_{\R}m_t(u)\,dt .
\end{equation}
To verify this even without global $L^1$ integrability, convolve $f$ with a smooth compactly supported probability kernel at a scale tending to zero. The smooth functions tend to zero at both ends of every line by $f\in L^q$. On a line, the variation is at least twice the sum of the suprema of the positive and negative parts, by visiting points near both extrema in their order on the line. Integrated variation is at most $|D_u f|(\R^n)$ by convolution. Along a sequence converging a.e., Fubini and Fatou bound the integral of the two essential suprema for $f$ by half this variation. The layer integrals of these essential suprema count exactly the fibers in \eqref{line-variation}.

Put $D_t=D_{n-1}(E_t)$ and $\delta=\delta_a(f)$. Apply \eqref{reverse} to \eqref{line-variation}. Using the definitions of the deficits, then the signed layer representation of $f$, gives
\begin{equation}\label{bv-transfer}
 1+\delta=\kappa_n^{1/q}N(a_f)
 \ge\int z_t(1-D_t)^{-1/n}dt
 \ge I:=\int z_t\,dt\ge\|f\|_q=1 .
\end{equation}
In particular $I$ is finite. With the probability measure $d\mu(t)=z_t\,dt/I$ we have
\[
 \E_\mu e_t=f/I,\qquad
 \E_\mu D_t\le n\delta ,
\]
using $(1-D_t)^{-1/n}\ge1+D_t/n$.

\begin{lemma}\label{layer-selection}
If $0\le\delta\le1$, then $\E_\mu\|e_t-f\|_q^q\le C_n\delta$. As $\delta\downarrow0$ through positive values, there is a level with
\[
 \|e_t-f\|_q^q\le\delta^{3/4},\qquad D_t\le n\delta(1+o(1)).
\]
\end{lemma}
\begin{proof}
Two same-sign layers are nested. Let $r\le1$ be the ratio of their volumes. Their normalized indicators have $q$th power distance $(1-r^{1/q})^q+1-r\le2(1-r)$, while the $q$th power of the midpoint norm is
\[
 J(r)=2^{-q}\big((1+r^{1/q})^q+1-r\big),\qquad
 J'(r)\ge\tfrac12-2^{-q}>0 .
\]
Since $J(1)=1$, their distance to the power $q$ is at most $C_n(1-J(r))$. Opposite-sign layers are disjoint and have $q$th power distance two and midpoint norm to the power $q$ equal to $2^{1-q}$. Thus for independent $s,t$ with law $\mu$, Jensen twice gives
\[
 \E_t\|e_t-f/I\|_q^q
 \le \E_{s,t}\|e_t-e_s\|_q^q
 \le C_n\big(1-I^{-q}\big)\le C_n'\delta .
\]
The first assertion follows from $1\le I\le1+\delta$. The first level condition holds on a set of probability $1-O(\delta^{1/4})$. Averaging $D_t$ on that set gives the second condition.
\end{proof}

\subsection{Volume changes in the functional distance}

For a set $K$ of finite positive measure, define $\alpha_*(K)$ as in $\alpha(K)$ but allow all ellipsoid volumes. For a fixed ellipsoid $Q$ put $r=|Q|/|K|$, $l=|K\cap Q|/|K|$. The normalized distance to its same-sign indicator of matching norm is
\begin{equation}\label{indicator-distance}
 d_Q=(1-l)+(1-l/r)+l|1-r^{-1/q}|^q.
\end{equation}
The opposite sign cannot improve the distance. If $d_Q$ is small the first two terms imply $r=1+O(d_Q)$. Hence $d_Q=|K\triangle Q|/|K|+O(d_Q^q+d_Q^2)$. Conversely a small relative symmetric difference gives the same first-order equivalence by \eqref{indicator-distance}. Taking infima,
\[
 d_a(\ind_K)\le\alpha(K),\qquad
 d_a(\ind_K)=(1+o(1))\alpha_*(K)\quad\text{as }\alpha_*(K)\to0.
\]
The proof of Theorem~\ref{thm:profile} applies verbatim to $\alpha_*$ with $L_{012}$ by Lemma~\ref{ell-distance}. In the truncation step the same comparison ellipsoid can be used before and after deletion, with just the change of numerator and denominator. Denote the resulting coefficient at $k=n-1$ by $C_*$.

\begin{proof}[Proof of Theorems~\ref{thm:bv} and \ref{thm:bvprofile}]
When $\delta=0$, almost every normalized layer agrees with $f$ by Lemma~\ref{layer-selection} and is an equality set by \eqref{bv-transfer}. For positive $\delta\to0$ use the selected layer. The distance to the common class of unit-norm ellipsoid indicators before taking the $q$th power is Lipschitz with constant one. Theorem~\ref{thm:affine} therefore gives
\[
 d_a(f)^{1/q}\le\|f-e_t\|_q+d_a(e_t)^{1/q}
 \le\delta^{3/(4q)}+C_n\delta^{1/(2q)} .
\]
This proves the global estimate since $d_a\le2^q$ for the remaining deficits. For the coefficient use instead $d_a(e_t)\le(C_*+o(1))\sqrt{D_t}$. We obtain
\[
 d_a(f)\le(\sqrt n\, C_*+o(1))\sqrt\delta .
\]
For the reverse bound apply Proposition~\ref{recovery} to smooth bodies with $k=n-1$. Convexity makes \eqref{line-variation} an equality on indicators by the projection formula, and hence
\[
 \delta_a(\ind_K)=(1-D_{n-1}(K))^{-1/n}-1\sim D_{n-1}(K)/n.
\]
The free-volume version of Lemma~\ref{ell-distance} and \eqref{indicator-distance} attain the coefficient in the limiting sense, proving \eqref{bv-formula}. It is positive already in degree three, proving sharpness.
\end{proof}

\begin{corollary}
Theorem~\ref{thm:bv} and the exact coefficient \eqref{bv-formula} hold also for Nguyen's affine logarithmic Sobolev deficit \cite[Corollary~5.4]{Ngu} on $BV(\R^n)\cap L^1(\R^n)$.
\end{corollary}
\begin{proof}
With $\rho=|f|/\|f\|_1$, this deficit is
\[
 1+\delta_a(f)-\frac{\|f\|_1}{\|f\|_q}
      \exp\left(\frac1n\int\rho\log\rho\right).
\]
Jensen gives $\int\rho\log\rho\le(q-1)^{-1}\log\int\rho^q$, with equality for normalized indicators. Thus the deficit is at least $\delta_a(f)$ and agrees with it on the examples giving the lower bound.
\end{proof}

\section*{Acknowledgment}

I asked that the research give priority to problems of established mathematical interest, that the closest results be checked early, and that promising arguments be pursued to their full range.
Astra, an AI assistant from OpenAI, identified the questions of Abas and Nguyen, checked the scope of the projection inequalities of Abas and Zhao, developed the proofs and drafted the paper. During separate reviews Astra checked the projective and boundary variations, refined the compactness argument for lines and the estimates for signed level sets, and derived the distinction between the two critical coefficients.


\begin{thebibliography}{99}
\bibitem{Abas}
O. Abas, Mean shadows of Borel sets: sharp stability and Petty's projection inequality,
preprint (22 December 2026), \arxiv{2612.37526v1}.

\bibitem{Gardner}
R. J. Gardner, \emph{Geometric Tomography}, 2nd ed., Encyclopedia of Mathematics and its Applications, vol.~58, Cambridge University Press, Cambridge, 2006.

\bibitem{LW}
Y. Lin and Y. Wu, The sharp quantitative Petty projection inequality,
preprint (27 December 2026), \arxiv{2612.43526v1}.

\bibitem{MY}
E. Milman and A. Yehudayoff, Sharp isoperimetric inequalities for affine quermassintegrals,
\href{https://doi.org/10.1090/jams/1013}{\emph{J. Amer. Math. Soc.} 36 (2023), 1061--1101}.

\bibitem{Ngu}
V. H. Nguyen, New approach to the affine P\'olya--Szeg\H{o} principle and the stability version of the affine Sobolev inequality,
\href{https://doi.org/10.1016/j.aim.2016.08.003}{\emph{Adv. Math.} 302 (2016), 1080--1110}.
\arxiv{1506.07335}.

\bibitem{Shadow}
Z. Nie, Sharp stability for shadows of linear and affine subspaces, companion preprint (2026).

\bibitem{Schneider}
R. Schneider, \emph{Convex Bodies: The Brunn--Minkowski Theory}, 2nd expanded ed., Encyclopedia of Mathematics and its Applications, vol.~151, Cambridge University Press, Cambridge, 2014.

\bibitem{Wang}
T. Wang, The affine Sobolev--Zhang inequality on $BV(\R^n)$, \emph{Adv. Math.} 230 (2012), 2457--2473.

\bibitem{Zhang}
G. Zhang, The affine Sobolev inequality, \emph{J. Differential Geom.} 53 (1999), 183--202.

\bibitem{Zhao}
G. Zhao, Gardner's conjecture on affine quermassintegrals,
preprint (30 December 2026), \href{https://aixiv.online/abs/2612.13223}{aiXiv:2612.13223v1}.
\end{thebibliography}
\end{document}